%% file: main.tex
\PassOptionsToPackage{dvipsnames}{xcolor}
\documentclass{llncs}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{array}
\usepackage{booktabs}
\usepackage{boxedminipage}
\usepackage{breakcites}
\usepackage{changepage}
\usepackage[
    n,
	advantage,
	operators,
	sets,
	adversary,
	landau,
	probability,
	notions,
	logic,
	ff,
	mm,
	primitives,
	events,
	complexity,
	asymptotics,
	keys
 ]{cryptocode}

\usepackage{etoolbox}
\usepackage{float}
\usepackage[section]{algorithm}
\usepackage[noend]{algpseudocode}

\newenvironment{widefigure}[1][t]{\begin{figure}[#1]}{\end{figure}}
\newenvironment{widealgorithm}[1][t]{\begin{algorithm}[#1]}{\end{algorithm}}
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\algrenewcommand\algorithmicensure{\textbf{Output:}}

\usepackage[dvipsnames]{xcolor}
\definecolor{tealish}{RGB}{38,116,148}
\usepackage[colorlinks=true,
            urlcolor=tealish,
            linkcolor=tealish,
            citecolor=tealish,
            breaklinks=true,
            pagebackref=true]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}
\Crefname{equation}{Equation}{Equation}
\Crefname{enumi}{Step}{Step}
\Crefname{algorithm}{Algorithm}{Algorithms}
\makeatletter
\crefname{ALG@line}{line}{lines}
\Crefname{ALG@line}{Line}{Lines}
\makeatother

\usepackage{ifthen}
\usepackage{multirow}
\usepackage{multicol}
\usepackage{mathtools}
\usepackage{mleftright}
\usepackage{mdframed}
\usepackage{orcidlink}
\usepackage{paralist}
\usepackage{pifont}
\usepackage{tikz}
\usepackage{thmtools}
\usepackage{thm-restate}
\usepackage{wrapfig}
\usepackage{xfrac}
\usepackage{xspace}
\usepackage{xparse}
\usetikzlibrary{decorations.pathreplacing}

\usepackage{tabu}
\usepackage{footnote}
\usepackage{adjustbox}
\renewcommand{\paragraph}[1]{\smallbreak\noindent{\bf #1.}}
\AtEndEnvironment{proof}{\phantom{}\qed}

\newcommand{\PreserveBackslash}[1]{\let\temp=\\#1\let\\=\temp}
\newcolumntype{C}[1]{>{\PreserveBackslash\centering}p{#1}}
\newcolumntype{R}[1]{>{\PreserveBackslash\raggedleft}p{#1}}
\newcolumntype{L}[1]{>{\PreserveBackslash\raggedright}p{#1}}

\newcommand{\lat}[1]{\mathcal{#1}}
\newcommand{\mat}[1]{\mathbf{#1}}
\newcommand{\vect}[1]{\mathbf{#1}}
\newcommand{\tuple}[1]{\overline{\vect{#1}}}

\newcommand{\transpose}{\mathsf{T}}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Orth}{O}

\providecommand{\Z}{\mathbb{Z}}
\providecommand{\Q}{\mathbb{Q}}
\providecommand{\R}{\mathbb{R}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Iso}{Iso}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Min}{Min}
\DeclareMathOperator{\Vor}{Vor}
\DeclareMathOperator{\shellsignature}{sig}
\DeclareMathOperator{\aff}{aff}
\hypersetup{pdftitle={Lattice Isomorphism in Single-Exponential Time via the Geometry of Shortest Vectors}}

\newcommand{\indtwoem}{\noindent\hspace*{2em}}
\usetikzlibrary{arrows.meta,calc}
\colorlet{figblue}{RoyalBlue}
\colorlet{figorange}{Orange}
\colorlet{figgreen}{ForestGreen}
\colorlet{figblueline}{figblue!80!black}
\colorlet{figorangeline}{figorange!85!black}
\colorlet{figorangetext}{figorangeline!82!black}
\colorlet{figgreenline}{figgreen!65!black}
\colorlet{figaxis}{black!50}
\colorlet{figgrid}{black!12}

\tikzset{
  diagram/.style={font=\small, line cap=round, line join=round,
    every node/.style={inner sep=2pt, align=center}},
  axis line/.style={-{Stealth[length=4pt,width=3pt]}, draw=figaxis, line width=.5pt},
  fig tick/.style={font=\footnotesize, text=black!75},
  fig point/.style={circle, inner sep=0pt, minimum size=5pt, fill=figblueline,
    draw=white, line width=.45pt},
  fig plane/.style={fill=figblue!7, draw=figblue!40, line width=.4pt},
  mapplain/.style={rounded corners=3pt, line width=.65pt, draw=black!55,
    fill=white, inner xsep=6pt, inner ysep=4pt},
  mapbox/.style={mapplain, draw=figblueline, fill=figblue!11},
  mapflow/.style={-{Latex[length=2.1mm,width=1.55mm]}, draw=black!80,
    line width=.7pt, rounded corners=3pt},
}
    \usepackage{fullpage}

\title{Lattice Isomorphism in Single-Exponential Time}

    \renewcommand{\email}[1]{{\ttfamily\textcolor{tealish}{#1}}}
    \author{
        Kaijie Jiang\inst{1}\orcidlink{0009-0003-3158-1979}
        \and
        Erkan Tairi\inst{2}\orcidlink{0000-0002-2283-4829}
    }
    \institute{   
        Tsinghua University\\
        \email{kjj101110@gmail.com}\medskip
        \and
        University of California, Berkeley\\
        \email{erkan.tairi@berkeley.edu}
    }

\begin{document}

\maketitle

    {\centering\small
    Created: November 20, 2026\par
    Updated: December 19, 2026\par}

\begin{abstract}
We give a deterministic algorithm that computes the full isometry coset
between two rank-$n$ lattices in $2^{O(n)}\operatorname{poly}(b)$ bit
operations, where $b$ is the total bit length of their positive definite
rational Gram matrices. When the lattices are isometric, the algorithm
returns one isometry and generators for the automorphism group of the
first lattice. Building on the generalized isolation lemma of Haviv and
Regev [SODA 2014], Aggarwal, Jiang, Li, and Liu [Eprint 2026] obtained
the previous best classical bound for decision and search with a
randomized algorithm running in $n^{n+o(n)}\operatorname{poly}(b)$ time.

\indtwoem We bypass this isolation step by comparing neighborhoods of shortest
vectors defined by a common threshold $s$ on normalized inner products.
For a large set of $A$ shortest vectors spanning $d$ dimensions, we
consider centers with at least $A^c$ neighbors for an absolute constant
$c>0$. Since an $r$-dimensional subspace contains at most $3^r$ shortest
vectors, each center and its neighbors span $\Omega(\log A)$ dimensions.
The difficulty is that these spans may overlap. We show that either they
determine a nonzero proper invariant subspace or we can select them
successively, gaining $\Omega(\log A)$ new dimensions at each step until
their joint span has dimension at least $d/2$. In the latter case, the
images of $O(d/\log A)$ centers determine the target neighborhoods, so
there are only $A^{O(d/\log A)}=2^{O(d)}$ image tuples to consider.
For each center and possible image, we recursively compare the
corresponding inner-product levels and reuse the results across all
tuples. To bound repeated branching, we keep the required neighbor count
fixed within each range of set sizes. When a level $F$ stays in the same
range after centering, its new threshold $s_F$ satisfies $1/s_F\ge 1/s+1$. A
spherical-code upper bound on $1/s$ limits the number of such steps in
each range, giving a single-exponential bound on the total branching
from these comparisons.

\indtwoem Each recursive comparison returns a coset of isometries on one piece.
To combine these cosets, we must find the choices of local maps that
preserve inner products between different pieces. When we combine
isometries of the shortest-vector sets with those of the projected
lattices, we must also determine which combinations map one original
lattice onto the other. Both tasks require filtering a coset $aG$ of
candidate maps that can have factorial size. Given generators of a finite
isometry group $G$ of a rank-$n$ reference lattice, we construct a
subgroup $H$ of index $2^{O(n)}$ with a faithful permutation action on
$O(n)$ points. We encode the inner-product constraints by colored pairs
of vectors and the lattice constraint by the sets of Voronoi-relevant
vectors. For each coset of $H$ in $G$, we reduce matching these records
to canonization on the $O(n)$-point domain. This recovers all compatible
maps in compact form in deterministic $2^{O(n)}$ time up to polynomial
factors in the input length.
\end{abstract}
    \makeatletter
    \renewcommand*{\l@title}[2]{}
    \renewcommand*{\l@author}[2]{}
    \makeatother
    \setcounter{tocdepth}{2}
    \tableofcontents
    \newpage
\section{Introduction}\label{sec:intro}
A lattice $\lat{L}\subseteq\R^m$ is a discrete additive subgroup.
It has a basis of linearly independent vectors $\vect{b}_1,\ldots,\vect{b}_n$.
Writing $\mat{B}=[\vect{b}_1\ \cdots\ \vect{b}_n]$, we have
$\lat{L}=\mat{B}\Z^n$, and each vector in $\lat{L}$ has unique integer
coordinates in this basis. The number $n\le m$ is the rank of $\lat{L}$. Two full-rank
lattices $\lat{L},\lat{L}'$ in $\R^n$ are isomorphic if $\mat{O}\lat{L}=\lat{L}'$ for
some orthogonal matrix
$\mat{O}\in\Orth_n(\R)=\{\mat{M}\in\R^{n\times n}:
\mat{M}^{\transpose}\mat{M}=\mat{I}_n \}$. The decision version of the \emph{Lattice
Isomorphism Problem} (LIP) asks whether such an isometry exists. The
search version asks for one when it does. For basis matrices $\mat{B}$ and
$\mat{B}'$ of the two lattices, $\mat{O}\lat{L}=\lat{L}'$ if
and only if $\mat{O}\mat{B}=\mat{B}'\mat{U}$ for some unimodular matrix $\mat{U}\in\GL_n(\Z)$.
The columns of $\mat{U}$ give the coordinates of $\mat{O}\vect{b}_1,\ldots,\mat{O}\vect{b}_n$ in
the basis $\mat{B}'$.

Even when all pairwise inner products $\langle \vect{b}_i,\vect{b}_j\rangle$ are
rational, the coordinates of the $\vect{b}_i$ can be irrational. Following
Haviv and Regev~\cite{SODA:HavReg14}, we therefore specify
each input lattice by its rational Gram matrix $\mat{G}=\mat{B}^{\transpose}\mat{B}$,
which describes the lattice exactly up to isometry. For $\vect{x}\in\Z^n$,
the squared length of $\mat{B}\vect{x}$ is $q_{\mat{G}}(\vect{x})=\vect{x}^{\transpose}\mat{G}\vect{x}$. We write
$\lat{L}_{\mat{G}}$ for the lattice defined by this form on $\Z^n$. A matrix
$\mat{U}\in\GL_n(\Z)$ represents an isometry $\lat{L}_{\mat{G}}\to \lat{L}_{\mat{G}'}$ precisely when
$q_{\mat{G}'}(\mat{U}\vect{x})=q_{\mat{G}}(\vect{x})$ for all $\vect{x}\in\Z^n$. Thus LIP is the classical
equivalence problem for positive definite quadratic forms under a
unimodular change of variables. We write $\Iso(\mat{G},\mat{G}')$ for this set
of isometries and $\Aut(\mat{G})$ for the automorphism group of $\lat{L}_{\mat{G}}$, so
\begin{equation}\label{eq:transport}
 \Iso(\mat{G},\mat{G}')=\{ \mat{U}\in\GL_n(\Z) : \mat{U}^{\transpose}\mat{G}'\mat{U}=\mat{G}\},
 \qquad \Aut(\mat{G})=\Iso(\mat{G},\mat{G}).
\end{equation}

The use of short vectors in lattice classification goes back to
Plesken and Pohst~\cite{PP85}. Plesken and Souvignier~\cite{PS97}
used them to compute isometries between lattices. Haviv and
Regev~\cite{SODA:HavReg14} gave a deterministic $n^{O(n)}$-time
algorithm that lists all isometries between two rank-$n$ lattices.%
\footnote{In discussing rank-dependent running times, we suppress
factors polynomial in the input bit length.}
They combined a shortest vector algorithm with a generalization of
the isolation lemma of Valiant and Vazirani~\cite{STOC:ValVaz85}.
On a well-rounded lattice, whose shortest vectors span the ambient
space, a suitably chosen dual vector isolates an ordered tuple of $n$ linearly independent shortest vectors. The image of the dual vector
determines the images of this tuple and hence the isometry.
Enumerating the possible images of the dual vector then recovers all
isometries.

Dutour Sikiri\'c, Haensch, Voight, and van Woerden~\cite{DHVW20}
approached LIP through the \emph{Graph Isomorphism Problem} (GIP).
They encode a lattice by a weighted graph on a generating set
preserved by isometries. They construct such a set using shortest
and closest vectors, or take the Voronoi-relevant vectors. The
weights record inner products, so a graph isomorphism gives a lattice
isometry. A canonical labeling of the graph yields a canonical form
for the Gram matrix. Babai~\cite{STOC:Babai16} gave a
quasipolynomial-time algorithm for GIP. The lattice graph has at least as many vertices as the lattice has
shortest vectors. This number can be $2^{\Omega(\sqrt n)}$ in
rank $n$~\cite{LK26,BHLS26}, while the best known general upper bound
is $2^{O(n)}$~\cite{KL78}. As \Cref{tab:ajll-comparison} shows, the
resulting worst-case time bound of $2^{O(n^c)}$ for some constant
$c>1$~\cite[Cor.~4.1.2]{DHVW20} is weaker than the $n^{O(n)}$ bound
of Haviv and Regev~\cite{SODA:HavReg14}.

Aggarwal, Jiang, Li, and Liu~\cite{ajll} refined the isolation approach
of Haviv and Regev. They showed that, for a well-rounded lattice of
rank $n$, a vector drawn from a discrete Gaussian of suitable width on
the dual lattice isolates $n-o(n)$ linearly independent shortest
vectors with constant probability. They adapted the Haviv--Regev
algorithm to compute a canonical form for the residual lattice of
rank $o(n)$. Using this form, they assign each such sample a label
so that two labels agree precisely when an isometry between the input
lattices maps one sample to the other. Their randomized algorithm
uses a birthday search for matching labels across the two dual lattices
to list all isometries in $n^{n+o(n)}$ time. In the QRAM model, their
quantum algorithm computes a compact description of the same set in
$n^{2n/3+o(n)}$ time.\footnote{Up to polynomial factors in the input
bit length, the respective time bounds are $(Cn\sqrt{\log n})^n$ and
$(Cn^2\log n)^{n/3}$ for an absolute constant $C$. The latter bound
also applies to the QRAM size. Both algorithms succeed with probability
at least $1-2^{-\Omega(n\log n)}$~\cite[Thms.~1.1--1.2]{ajll}.}

The classical bound is nearly optimal for explicit enumeration.
For $\mat{G}=\mat{G}'=\mat{I}_n$, the isometries are exactly the signed permutation
matrices, of which there are $2^n n!=n^{n+o(n)}$. For $n>10$, this
is the largest possible number of automorphisms of a rank-$n$
lattice~\cite{Feit96}. This leaves open how much faster one can
decide whether an isometry exists or find a single isometry.

As for the complexity-theoretic aspects of LIP, Dutour Sikiri\'c,
Sch\"urmann, and Vallentin~\cite{DSSV09} showed that GIP reduces
to decision LIP in polynomial time. Bennett and Win~\cite{DCC:BenWin25}
gave an analogous reduction for the monomial version of the
\emph{Code Equivalence Problem} (CEP) over prime fields whose order is polynomially bounded in the block length.
Haviv and Regev~\cite{SODA:HavReg14} placed decision LIP in the
statistical zero-knowledge class $\mathsf{SZK}$. Jiang and
Liu~\cite{C:JiaLiu26} showed that every decision problem
with a randomized polynomial-time Turing reduction to search LIP
lies in $\mathsf{AM}\cap\mathsf{coAM}$. Since the shortest vector
problem (SVP) and the closest vector problem (CVP) are both
NP-hard~\cite{STOC:Ajtai98,Wan26,vEB81}, such a reduction from
either problem to search LIP would collapse the polynomial hierarchy.
Yet for lattices of rank $n$, one can find a shortest or closest
vector deterministically in $2^{O(n)}$ time~\cite{STOC:MicVou10},
whereas the best previous classical bound for general LIP was
$n^{n+o(n)}$, even for decision~\cite{ajll}.

In 2014, Haviv and Regev~\cite{SODA:HavReg14} asked whether one
could decide lattice isomorphism faster than by enumerating all
isometries. The history of SVP suggests a natural target. Kannan's
enumeration algorithm~\cite{STOC:Kannan83a} solved SVP in $n^{O(n)}$
time, and the randomized sieve of Ajtai, Kumar, and
Sivakumar~\cite{STOC:AjtKumSiv01} reduced this bound to $2^{O(n)}$.
\emph{Can we likewise solve both decision and search LIP in
$2^{O(n)}$ time for lattices of rank $n$?}

\subsection{Our Result}
We give a deterministic $2^{O(n)}$-time algorithm for the worst-case LIP.
When the lattices are isomorphic, the algorithm returns one isometry
and generators for the automorphism group of the source lattice.
Together they describe the entire isometry coset.

\begin{theorem}[Compact lattice isomorphism]\label{thm:lip}
Given positive definite rational Gram matrices $\mat{G},\mat{G}'$ of rank $n$ and
total bit length $b$, \Cref{alg:lip} computes $\Iso(\mat{G},\mat{G}')$ in
$2^{O(n)}\operatorname{poly}(b)$ deterministic bit operations. It
returns $\varnothing$ if the lattices are nonisomorphic. Otherwise it
returns $\mat{U}\in\GL_n(\Z)$ and a set $S\subseteq\GL_n(\Z)$ such that
\[
 \mat{U}^{\transpose}\mat{G}'\mat{U}=\mat{G},\qquad
 \langle S\rangle=\Aut(\mat{G}),\qquad
 \Iso(\mat{G},\mat{G}')=\mat{U}\langle S\rangle .
\]
\end{theorem}

The theorem gives the same bound for decision and search. To list all
$N=|\Iso(\mat{G},\mat{G}')|$ isometries, we enumerate the group generated by $S$
and multiply each element on the left by $\mat{U}$. The total time is
$(2^{O(n)}+N)\operatorname{poly}(b)$ (\Cref{cor:list}).
\Cref{tab:ajll-comparison} summarizes the bounds for rational Gram
matrices.

\begin{table}[htbp]
\centering
\caption{Worst-case running times for general rank-$n$ LIP, up to factors
polynomial in the input bit length. Here $N=|\Iso(\mat{G},\mat{G}')|$ is the number of isometries
and $c>1$ is an absolute constant in the canonical form bound.}
\label{tab:ajll-comparison}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Algorithm & Output & Time \\
\midrule
Simple Algorithm (See \Cref{sec:intro-geometry}) & Explicit list & $2^{O(n^2)}$ \\
\cite{SODA:HavReg14} & Explicit list & $n^{O(n)}$ \\
\cite{DHVW20} & Canonical form & $2^{O(n^c)}$ \\
\cite{ajll}, randomized & Explicit list & $n^{n+o(n)}$ \\
\cite{ajll}, quantum  & Compact coset & $n^{2n/3+o(n)}$ \\
\midrule
This work, deterministic & Compact coset & $2^{O(n)}$ \\
This work, deterministic & Explicit list & $2^{O(n)}+N$ \\
\bottomrule
\end{tabular}
\end{table}

Our approach to LIP differs from those used in previous
work~\cite{SODA:HavReg14,DHVW20,ajll}.
We compare neighborhoods defined by the inner products among shortest
vectors. Any isometry that sends a shortest vector $\vect{z}$ to $\vect{z}'$ must
also send the entire neighborhood of $\vect{z}$ onto that of $\vect{z}'$. If the
neighborhood spans determine a proper subspace that every isometry
must map to its counterpart, we split the problem along that subspace.
Otherwise, we choose a few centers and try their possible images.
For each proposed match $\vect{z}\mapsto\vect{z}'$ and each normalized
inner product $a$, we recursively compare the neighbors $\vect{x}$ of
$\vect{z}$ satisfying $\langle\vect{z},\vect{x}\rangle=a\|\vect{z}\|^2$
with the neighbors $\vect{x}'$ of $\vect{z}'$ satisfying
$\langle\vect{z}',\vect{x}'\rangle=a\|\vect{z}'\|^2$. These two sets lie in affine
hyperplanes perpendicular to $\vect{z}$ and $\vect{z}'$, respectively, so after
centering them the recursive call has strictly smaller dimension.
In the technical overview below, we explain how this recursion yields
a $2^{O(n)}$-time algorithm.

\paragraph{Formal Verification}
\Cref{thm:lip} and its cost bound on a word RAM have been formalized
in Lean~4 with Mathlib. The source code is publicly
available.\footnote{\url{https://github.com/etairi/shortest-vector-lip}}{}
The default build assumes five finite group theorems, including those
of~\cite{fgGK,fgRobinson,collins}. An optional build proves them using
AxiomMath's Lean formalization of the classification of finite simple
groups.\footnote{\url{https://github.com/AxiomMath/CFSG}} In this build,
the axiom audit reports only the standard foundations of Lean.

\paragraph{Related Work}
Jiang and Liu~\cite{C:JiaLiu26} showed that search LIP is equivalent
to computing generators for a lattice automorphism group under
randomized polynomial-time Turing reductions. Counting isometries
reduces to search under the same reductions, and the count $|\Iso(\mat{G},\mat{G}')|$ is positive
exactly when the lattices are isomorphic. In fact, an oracle for
automorphism group orders alone suffices for decision
LIP~\cite[Thm.~1.4]{C:JiaLiu26}. They also reduced the \emph{Lattice
Orthogonal Decomposition Problem} (LODP), which asks for the indecomposable
orthogonal summands of a lattice, to search LIP. Given a
Korkine--Zolotarev basis, join two basis vectors whenever their inner
product is nonzero. Each connected component then gives a basis of
one summand~\cite[Thm.~1.2]{C:JiaLiu26}. A Korkine--Zolotarev basis
can be computed using at most $n$ calls to an exact SVP solver, giving a classical $2^{O(n)}$-time algorithm for LODP. 
Recently, Anthropic~\cite[Thm.~31.1]{Ant26} and Jiang, Wang, and
Wang~\cite[Thm.~1.1]{JWW26} gave quantum algorithms for LODP on a
rational Gram matrix in time $\exp(O(\log^2(n+2)))\operatorname{poly}(b)$. This also solves search $\Z$LIP, the problem of finding an isometry from a given lattice $\lat{L}$ to $\Z^n$ under the promise that one
exists.\footnote{The study of $\Z$LIP goes back to early work on lattice
signatures~\cite{EC:GenSzy02,EC:Szydlo03}. The problem and its
structured variants have since been studied extensively%
~\cite{IMA:GeiSma03,C:LenSil14,JC:LenSil17,LS19,Hun24,%
PQCRYPTO:BlaMil21,EC:BGPS23,AC:JWLLYW23,DCC:Ducas24,PQCRYPTO:BamNgu24}. }
In that case, choosing a generator of each indecomposable summand
gives an orthonormal basis of $\lat{L}$. For general LIP one must still match
isometric summands and find an isometry for each pair. When both input
lattices are indecomposable, this leaves the original rank-$n$ problem.

In cryptography, Ducas and van Woerden~\cite{EC:DucvWo22} used LIP
for identification, key encapsulation, and digital signatures. The
Hawk signature scheme~\cite{AC:DPPW22} uses module-LIP. Other
constructions based on LIP and its variants, including $\Z$LIP,
give public-key encryption~\cite{EC:BGPS23,ARLW24}, homomorphic
encryption~\cite{EPRINT:LepRovvan25}, and fully homomorphic
encryption~\cite{TCC:BraMalMar25,C:BenLaiSte26}. They also include
blind and strong designated-verifier signatures~\cite{Pha25,HKS26,vNdP26}
and commitments~\cite{EC:JWLLGP25,C:LJJPW26}. Our algorithm gives an
asymptotic worst-case bound. Estimating its cost for these schemes
requires an analysis specific to their parameters and instance
distributions.

Recently, Qiao and Zhang~\cite{QZ26} gave a polynomial-time
algorithm for testing isomorphism of finite groups given by
their multiplication tables.
A key ingredient is their $q^{O(n)}$-time algorithm for testing
isomorphism of $n\times n\times n$ tensors over $\mathbb{F}_q$,
which uses a dichotomy similar to ours~\cite[Sec.~8.2]{QZ26}.
They enumerate the possible images of a vector that yields a
high-rank contraction, much as we do for centers whose neighborhoods
substantially enlarge the current span.
In the other case, both algorithms compute a canonical shrunk
subspace, which yields a large common zero block in their setting
and a nonzero proper invariant subspace in ours.

\subsection{Technical Overview}\label{sec:intro-geometry}
We write $\vect{x}$ for a column vector with coordinates $x_i$ and
$\tuple{x}=(\vect{x}_1,\ldots,\vect{x}_k)$ for an ordered tuple of vectors.
For a set $X$ of vectors, write $\Q X$ for its rational span, $\Z X$
for its integer span, and $\aff X$ for its affine hull over $\Q$.
We write $\Iso(X,X')$ for the linear isometries from $\Q X$ to
$\Q X'$ carrying $X$ onto $X'$, and $\Aut(X)=\Iso(X,X)$.
When comparing two inputs, primes mark the target data.
All logarithms are to base two unless indicated otherwise.

We first recall how Haviv and Regev~\cite[Lem.~4.3 and Alg.~2]{SODA:HavReg14}
use orthogonal projection to reduce general LIP to the well-rounded
case. For a lattice $\lat{K}$ of rank $r>0$, let
$\lambda_1(\lat{K})=\min_{\vect{0}\ne\vect{x}\in\lat{K}}\|\vect{x}\|$.
Its \emph{shortest shell} and the span of this shell are
\[
  X=\Min(\lat{K})=\{\vect{x}\in\lat{K}:\|\vect{x}\|=\lambda_1(\lat{K})\},
  \qquad V=\Q X,\qquad d=\dim V.
\]
Consider the two lattices
\[
             \lat{M}=\lat{K}\cap V,\qquad \lat{J}=\pi_{V^\perp}\lat{K},
\]
where $\pi_{V^\perp}$ denotes orthogonal projection onto $V^\perp$.
The first lattice is well-rounded since it contains $d$ independent
shortest vectors of $\lat{K}$. The second has rank $r-d$. Define
$X',V',\lat{M}',\lat{J}'$ in the same way for a second lattice $\lat{K}'$ of rank $r$.
Every isometry $\lat{K}\to \lat{K}'$ sends $X$ onto $X'$. It maps $V$ onto $V'$
and commutes with the corresponding projections, so it induces
isometries $c:\lat{M}\to \lat{M}'$ and $t:\lat{J}\to \lat{J}'$. Conversely, a pair $(c,t)$
determines a unique orthogonal map $c\oplus t$ between the rational spans
of $\lat{K}$ and $\lat{K}'$. The pair extends to a lattice isometry precisely when
$(c\oplus t)\lat{K}=\lat{K}'$. For example, let $\lat{K}=\Z(2,0)+\Z(1,3)$ and
$\lat{K}'=2\Z\times 3\Z$. The shortest vectors of both lattices span
$V=\Q(1,0)$, and we have
\[
  \lat{K}\cap V=\lat{K}'\cap V=2\Z\times\{0\},\qquad
  \pi_{V^\perp}\lat{K}=\pi_{V^\perp}\lat{K}'=\{0\}\times 3\Z.
\]
However, the fiber over $(0,3)$ is $(2\Z+1)\times\{3\}$ in $\lat{K}$ and
$2\Z\times\{3\}$ in $\lat{K}'$. Thus the identity maps on $\lat{M}$ and $\lat{J}$ do
not extend to an isometry from $\lat{K}$ to $\lat{K}'$ (see \Cref{ex:parity}).

Applying the same argument to $\lat{J}$ reduces general LIP to a sequence
of well-rounded instances. Given explicit lists of their isometries,
we can work backwards, testing every pair at each step. When both
lists are nonempty, their product has size $|\Aut(\lat{M})|\cdot|\Aut(\lat{J})|$.
The product group acts faithfully on the rank-$r$ lattice $\lat{M}\oplus \lat{J}$,
so this size is at most $2^r r!$ for $r>10$~\cite{Feit96}. Over at
most $n$ projections of a rank-$n$ input, this gives at most
$n^{n+o(n)}$ pair tests. Even the first split can produce
$n^{n+o(n)}$ candidate pairs. For $\lat{K}=\lat{K}'=\Z^{n-1}\oplus 2\Z$, every
signed permutation of the first $n-1$ coordinates can be combined
with either choice of sign on the last coordinate. Thus all
$2^n(n-1)!$ pairs extend to isometries of $\lat{K}$.

\paragraph{A Simple Algorithm for Well-Rounded Lattices}
Let $\lat{M}$ and $\lat{M}'$ be well-rounded lattices of rank $d$. We first list
the shortest vectors of both lattices in deterministic $2^{O(d)}$ time
using the Voronoi algorithm of Micciancio and
Voulgaris~\cite{STOC:MicVou10} (\Cref{lem:min-shell}).
By well-roundedness, we can fix an ordered tuple $(\vect{x}_1,\ldots,\vect{x}_d)$
of linearly independent shortest vectors of $\lat{M}$. Each ordered tuple
$(\vect{x}'_1,\ldots,\vect{x}'_d)$ of independent shortest vectors of $\lat{M}'$ determines
a unique linear map between the rational spans sending $\vect{x}_i$ to $\vect{x}'_i$ for
every $i$. This map preserves inner products exactly when the two
tuples have the same Gram matrix. To check that it also maps $\lat{M}$ onto
$\lat{M}'$, we test whether its matrix in the given lattice bases belongs
to $\GL_d(\Z)$. The tuples that pass both tests give every lattice
isometry exactly once.

Since $\lat{M}'$ has at most $3^d$ shortest vectors,\footnote{Scale $\lat{M}'$
so that $\lambda_1(\lat{M}')=1$. Distinct shortest vectors are then at
distance at least $1$, since their difference is a nonzero lattice
vector. The open balls of radius $1/2$ centered at these vectors
are disjoint and lie in the ball of radius $3/2$ about the origin.
Comparing $d$-dimensional volumes gives the bound.}
there are at most $3^{d^2}$ tuples to test. Together with the
preceding recursion, this gives a deterministic $2^{O(n^2)}$-time
algorithm for listing all isometries between two rank-$n$ lattices
without an isolation lemma (\Cref{tab:ajll-comparison})\footnote{This simple algorithm was also mentioned in \cite{SODA:HavReg14}}.

To solve decision and search LIP in $2^{O(n)}$ time, we face two
questions. First, how can we compare the two sets of shortest vectors
without trying all possible images of $(\vect{x}_1,\ldots,\vect{x}_d)$?
Second, given compact descriptions of $\Iso(\lat{M},\lat{M}')$ and $\Iso(\lat{J},\lat{J}')$,
how can we obtain one for the pairs $(c,t)$ satisfying
$(c\oplus t)\lat{K}=\lat{K}'$ without enumerating the entire product?

\paragraph{Comparing Neighborhoods}
To address the first question, let $X=\Min(\lat{M})$ and $X'=\Min(\lat{M}')$.
We first check that the two sets have the same size $A=|X|$, the
same radius $\rho=\lambda_1(\lat{M})$, and spans of the same dimension $d$.
For distinct $\vect{x},\vect{y}\in X$, the separation $\|\vect{x}-\vect{y}\|\ge\rho$ gives
\[
  t(\vect{x},\vect{y}):=\frac{\langle \vect{x},\vect{y}\rangle}{\rho^2}
        =1-\frac{\|\vect{x}-\vect{y}\|^2}{2\rho^2}\le \tfrac12.
\]
For $\vect{z}\in X$, write $F_{\vect{z},a}=\{\vect{x}\in X\setminus\{\vect{z}\}:t(\vect{z},\vect{x})=a\}$.
If an isometry $u$ sends $\vect{z}$ to $\vect{z}'$, then $uF_{\vect{z},a}=F'_{\vect{z}',a}$
for every $a$. Thus choosing the image of one vector determines
the images of several sets at once. We want to choose a few vectors
whose neighborhoods together span many dimensions.

Let $D$ be the input rank of the current lattice call. We use $D$
to set the cutoff for the graph algorithm below. The same cutoff
applies to the shortest-vector sets of all lattices in the projection
sequence and to every subset of these sets that we compare recursively.
Sets of at most one point are handled directly.
For small $A\ge 2$, we color each edge $\{\vect{x},\vect{y}\}$ in the complete
graphs on $X$ and $X'$ by $\langle \vect{x},\vect{y}\rangle$. A color-preserving
bijection $X\to X'$ preserves all pairwise inner products and
therefore extends uniquely to a linear isometry between the two spans.
In the small-set case of \Cref{sec:shell}, the cutoff guarantees
$\log A=O((\log(2D))^3)$. We subdivide each edge with a vertex of
the same color and give all original vertices a common color distinct
from the edge colors. The resulting graphs have $O(A^2)$ vertices
each. Babai's algorithm~\cite{STOC:Babai16} therefore tests whether
they admit a color-preserving isomorphism in time
\[
  2^{(\log A)^{O(1)}}
  \le 2^{(\log(2D))^{O(1)}}
  \le 2^{O(D)}.
\]

If the test succeeds, we find one isometry $u:X\to X'$ by fixing
the images of the points one at a time. To obtain generators for
$\Aut(X)$, we apply the same procedure to $X$ itself. For each point
in turn, we fix all preceding points and find one automorphism for
each possible image of the current point. Together these automorphisms
generate $\Aut(X)$. The number of tests is polynomial in $A$, so we
obtain $\Iso(X,X')=u\Aut(X)$ in $2^{O(D)}$ time.

For larger $A$, let $h$ be the power of two satisfying
$h\le\log A<2h$ and put $B=2^{h/4}$. Let $s=s_h(X)$ be the largest value for
which some $\vect{z}\in X$ has at least $B$ neighbors $\vect{x}$ with $t(\vect{z},\vect{x})\ge s$.
By the choice of $s$,
\[
\begin{aligned}
  \bigl|\{\vect{x}\in X\setminus\{\vect{z}\}:t(\vect{z},\vect{x})\ge s\}\bigr|
    &\ge B &&\text{for some } \vect{z}\in X,\\
  \bigl|\{\vect{x}\in X\setminus\{\vect{z}\}:t(\vect{z},\vect{x})>s\}\bigr|
    &< B &&\text{for every } \vect{z}\in X.
\end{aligned}
\]
The threshold is positive by \Cref{lem:shell-quantile}. If the
thresholds for $X$ and $X'$ differ, we reject. For each $\vect{z}\in X$, put
\[
  N_{\vect{z}}=\{\vect{x}\in X\setminus\{\vect{z}\}:t(\vect{z},\vect{x})\ge s\},\qquad
  U_{\vect{z}}=\Q(\{\vect{z}\}\cup N_{\vect{z}}).
\]
Let $Z=\{\vect{z}\in X:|N_{\vect{z}}|\ge B\}$ be the set of eligible centers.
For every $\vect{z}\in Z$, the
packing bound in $U_{\vect{z}}$ gives $B\le 3^{\dim U_{\vect{z}}}$, so
$\dim U_{\vect{z}}=\Omega(\log A)$.

A key step in our algorithm is the following dichotomy for the
neighborhood spans $U_{\vect{z}}$. We first ask whether some subspace
$W\subseteq\Q X$ satisfies
\[
  \frac{\sum_{\vect{z}}\dim(W\cap U_{\vect{z}})}{\sum_{\vect{z}}\dim U_{\vect{z}}}
  > \frac{\dim W}{d},
\]
where both sums range over $\vect{z}\in Z$. The left-hand side
is the fraction of the total dimension of the $U_{\vect{z}}$ that lies in $W$,
counting each center separately.

If such a $W$ exists, we maximize the difference between the two
sides. Since equality holds for $W=\{\vect{0}\}$ and
$W=\Q X$, every maximizer is nonzero and proper.
The maximizers are closed under intersection, and \Cref{lem:shell-cut}
computes their unique smallest member $W$. Let $W'$ be the corresponding
subspace for $X'$. Every isometry $u\in\Iso(X,X')$ then satisfies
$uW=W'$ and $u(W^\perp)=(W')^\perp$. 
As we explain below, this gives
two lower-rank lattice calls when both $W$ and $W^\perp$ have
dimension greater than $d/3$. Otherwise, we make one lattice call
on the smaller subspace and compare the fibers of the orthogonal
projection onto it.

If the strict inequality fails for every $W$, we choose the centers
greedily. Let $U$ be the sum of the neighborhood spans chosen so far,
initially $U=\{\vect{0}\}$. While $\dim U<d/2$, taking $W=U$ gives
\[
  \sum_{\vect{z}}\dim(U\cap U_{\vect{z}})
  \le \frac{\dim U}{d}\sum_{\vect{z}}\dim U_{\vect{z}}
  < \frac12\sum_{\vect{z}}\dim U_{\vect{z}}.
\]
Hence some eligible $\vect{z}$ satisfies $\dim(U\cap U_{\vect{z}})<\dim U_{\vect{z}}/2$.
For this $\vect{z}$,
\[
  \dim(U+U_{\vect{z}})-\dim U
  =\dim U_{\vect{z}}-\dim(U\cap U_{\vect{z}})>\tfrac12\dim U_{\vect{z}}.
\]
Since each eligible $U_{\vect{z}}$ has dimension $\Omega(\log A)$, we gain
$\Omega(\log A)$ dimensions at each step by choosing an eligible
center $\vect{z}$ that maximizes $\dim(U+U_{\vect{z}})$ and replacing $U$ by $U+U_{\vect{z}}$.
After $k=O(1+d/\log A)$ steps, the chosen centers $\vect{z}_1,\ldots,\vect{z}_k$
satisfy
\[
  U=U_{\vect{z}_1}+\cdots+U_{\vect{z}_k},\qquad \dim U\ge d/2.
\]

Since $A\le 3^d$, there are at most $A^k=2^{O(d)}$ candidate image
tuples $\tuple{z}'=(\vect{z}'_1,\ldots,\vect{z}'_k)$ of distinct centers in $Z'$.
For each tuple, we combine the maps on
the corresponding inner-product levels with the prescribed matches
$\vect{z}_i\mapsto \vect{z}'_i$. This gives a compact description of the possible
isometries $c:U\to U'$, where $U'=\sum_i U'_{\vect{z}'_i}$. If such a $c$
exists, a lattice call of rank $d-\dim U\le d/2$ computes the
isometries $t$ from $\pi_{U^\perp}(\Z X)$ to
$\pi_{(U')^\perp}(\Z X')$. The tuple is feasible precisely when
some $u=c\oplus t$ satisfies $uX=X'$. Later in this overview, when
we return to the full lattice, we explain how to use \Cref{cor:records} to compute a compact description of all such $u$. For each fixed match $\vect{z}_i\mapsto \vect{z}'$,
all tuples with $\vect{z}'_i=\vect{z}'$ use the same comparisons of $F_{\vect{z}_i,a}$
with $F'_{\vect{z}',a}$ for $a\ge s$. We therefore compare each such pair only once.

\paragraph{Comparing Inner Product Levels}
Fix a match $\vect{z}_i\mapsto \vect{z}'$. If $|F_{\vect{z}_i,a}|\ne|F'_{\vect{z}',a}|$ for
some $a\ge s$, we discard every tuple prescribing this match.
Otherwise, fix a nonempty level $F=F_{\vect{z}_i,a}$ and its counterpart
$F'=F'_{\vect{z}',a}$. Since $\langle \vect{z}_i,\vect{x}\rangle=a\rho^2$ for every
$\vect{x}\in F$, the affine span of $F$ has dimension at most $d-1$.
Let $\vect{o}_F$ be the point of $\aff F$ closest to the origin, and define
$\vect{o}_{F'}$ in the same way for $F'$. An isometry sending $F$ onto $F'$
must send $\vect{o}_F$ to $\vect{o}_{F'}$, so we discard the match if
$\|\vect{o}_F\|\ne\|\vect{o}_{F'}\|$. Otherwise, we compare $F-\vect{o}_F$ with $F'-\vect{o}_{F'}$
recursively. Indeed, $\vect{x}-\vect{o}_F$ is orthogonal to $\vect{o}_F$ for every $\vect{x}\in F$,
so the centered points have a common squared norm
$\rho^2-\|\vect{o}_F\|^2$. Their pairwise distances are unchanged and hence
are at least $\rho$ for distinct points. 
The recursive call computes $\Iso(F-\vect{o}_F,F'-\vect{o}_{F'})$ in dimension at most
$d-1$. Extending each resulting map by $\vect{o}_F\mapsto \vect{o}_{F'}$
gives exactly $\Iso(F,F')$ on the original spans (\Cref{lem:center}).

How do we combine the maps from different levels? 
Suppose $u_a$ maps each level $F_{\vect{z}_i,a}$ isometrically onto $F'_{\vect{z}',a}$.
A single linear isometry on $U_{\vect{z}_i}$ extends these maps and sends $\vect{z}_i$ to
$\vect{z}'$ precisely when
\[
  \langle u_a \vect{x},u_b \vect{y}\rangle=\langle \vect{x},\vect{y}\rangle
  \qquad(\vect{x}\in F_{\vect{z}_i,a},\ \vect{y}\in F_{\vect{z}_i,b},\ a\ne b).
\]
The inner products with $\vect{z}_i$ are already fixed by the level $a$.
These equalities preserve the Gram matrix of the entire neighborhood together with its center, even when different level spans intersect.
Given the level cosets $\Iso(F_{\vect{z}_i,a},F'_{\vect{z}',a})$ and the prescribed
match $\vect{z}_i\mapsto \vect{z}'$, \Cref{lem:glue} computes a compact description
of all isometries $c:U_{\vect{z}_i}\to U'_{\vect{z}'}$ satisfying $c\vect{z}_i=\vect{z}'$ and
$cN_{\vect{z}_i}=N'_{\vect{z}'}$. Its proof uses \Cref{cor:records} to impose the
inner-product conditions between each new level and the levels already
combined. We will outline the proof of this corollary later.

We store the resulting coset $M_{i,\vect{z}'}$ for each pair
$(\vect{z}_i,\vect{z}')$. There are at most $kA$ such pairs and at most
$A$ common nonempty levels per pair,
so at most $kA^2$ recursive comparisons of centered levels suffice
for all candidate tuples. For each tuple $\tuple{z}'$, we
apply \Cref{lem:glue} to its $k$ stored cosets to obtain the possible
maps $c:U\to U'$. Combining these with the isometries $t$ between
the projected lattices and retaining the sums $u=c\oplus t$ with
$uX=X'$ gives exactly
\[
  C_{\tuple{z}'}=\{u\in\Iso(X,X'):u\vect{z}_i=\vect{z}'_i \text{ for }1\le i\le k\}.
\]
Each $u\in\Iso(X,X')$ occurs in the unique coset indexed by
$(u\vect{z}_1,\ldots,u\vect{z}_k)$. If all tuples give the empty set, we return
$\varnothing$. Otherwise, \Cref{lem:assembly-merge} gives a compact description of their union, $\Iso(X,X')$.

At a single node, we make at most $kA^2$ recursive calls on centered
levels. To bound the size of the recursion tree, we also need to know
how often such a step can recur along a path while the number of
points stays in the same range $h$. We track how the angles change
under centering. With $B$ fixed, centering an exact level increases
the angles between its vectors and raises $1/s$ by at least one.
The spherical-code estimate in \Cref{lem:shell-quantile} bounds how
large $1/s$ can become while at least $2^h$ points remain.

Suppose that $F=F_{\vect{z}_i,a}$ with $a\ge s$ and that $F-\vect{o}_F$ lies in
the same size range $h$ as $X$. Then $F-\vect{o}_F$ has at least two points
and uses the same neighbor count $B$ as $X$. Put
$v=\|\vect{o}_F\|^2/\rho^2<1$. Every $\vect{x}\in F$ satisfies
$\langle \vect{z}_i,\vect{x}\rangle=a\rho^2$. The same equality holds for
$\vect{o}_F\in\aff F$, so Cauchy--Schwarz gives $v\ge a^2$. For distinct
$\vect{x},\vect{y}\in F$, the normalized inner product after centering is
\[
  \frac{\langle \vect{x}-\vect{o}_F,\vect{y}-\vect{o}_F\rangle}{\rho^2-\|\vect{o}_F\|^2}
  =\frac{t(\vect{x},\vect{y})-v}{1-v}.
\]
If a point of $F-\vect{o}_F$ had $B$ neighbors with normalized inner product
strictly greater than $(s-v)/(1-v)$, the corresponding point of
$X$ would have $B$ neighbors with normalized inner product strictly
greater than $s$, contradicting the choice of $s$. Thus the new
threshold $s_F=s_h(F-\vect{o}_F)$ satisfies $s_F\le (s-v)/(1-v)$. Since
$v\ge a^2\ge s^2$ and $s_F>0$ by \Cref{lem:shell-quantile}, we obtain
\[
  0<s_F\le\frac{s-v}{1-v}
       \le\frac{s-s^2}{1-s^2}
       =\frac{s}{1+s},
  \qquad
  \frac1{s_F}\ge\frac1s+1.
\]
For any other subset $F$ whose centered points remain in the same range,
the same count gives $s_F\le (s-v)/(1-v)\le s$, since $v\ge 0$.
Thus $1/s$ never decreases within this range and increases by at
least one at each exact-level step.

To bound $1/s$ from above, repeatedly choose a remaining point of
$X$ and remove it together with all its remaining neighbors of
normalized inner product strictly greater than $s$. Each step
removes at most $B$ points. After normalization, the chosen points
give at least $A/B\ge 2^{3h/4}$ unit vectors with pairwise inner
products at most $s$. For sufficiently large $D$, the spherical-code
estimate in \Cref{lem:shell-quantile} therefore gives
\[
  \frac1s=O\!\left(\sqrt{\frac{D\log(2+D/h)}{h}}\right).
\]

Since set sizes never increase along a path between lattice calls,
a path that leaves range $h$ cannot return to it. Including a
possible last step out of the range, at most
$O(1+\sqrt{D\log(2+D/h)/h})$ level steps on the path start in
range $h$. 
At each such step there are at most $kA^2=2^{O(h)}$
choices for the recursive call on centered levels, so the logarithmic branching cost is $O(h)$ per step. 
As we show next, multiplying this cost by the number of steps in each range and summing over $h$ gives a total of $O(D)$ for all level steps along the path between lattice calls.

\paragraph{Splitting along an Invariant Subspace}
Now suppose the neighborhood spans determine a nonzero proper
subspace $W$. Every isometry $u:X\to X'$ maps $W$ onto $W'$
and $\Z X$ onto $\Z X'$. If both $W$ and $W^\perp$ have dimension
greater than $d/3$, we compare the two pairs of lattices
\[
  (\Z X)\cap W,\quad (\Z X')\cap W',
  \qquad\text{and}\qquad
  \pi_{W^\perp}(\Z X),\quad \pi_{(W')^\perp}(\Z X').
\]
Each call has rank at most $2d/3$. From the two isometry cosets
we retain all orthogonal sums $u$ satisfying $uX=X'$.

Suppose instead that the smaller of $W$ and $W^\perp$ is $E$ of
dimension $w\le d/3$, and let $E'$ be its counterpart. A lattice
call on $E^\perp$ could have rank $d-1$. We make one lattice call
of rank $w$ and compare the fibers over $E$. Write
\[
  Y=\pi_E X,\qquad F_{\vect{y}}=\{\vect{x}\in X:\pi_E \vect{x}=\vect{y}\}\quad(\vect{y}\in Y),
\]
and define $Y'$ and $F'_{\vect{y}'}$ using $E'$. Comparing $\Z Y$
with $\Z Y'$ and retaining the maps $g$ with $gY=Y'$ gives
$\Iso(Y,Y')$. If this coset is empty, we reject. Otherwise, for
every $u\in\Iso(X,X')$, the relation $uE=E'$ implies
\[
  \pi_{E'}u=(u|_E)\pi_E,\qquad uF_{\vect{y}}=F'_{(u|_E)\vect{y}}\quad(\vect{y}\in Y).
\]
We therefore compare each pair $F_{\vect{y}},F'_{\vect{y}'}$ of equal size once.
Since $F_{\vect{y}}\subseteq \vect{y}+E^\perp$, its centered span has dimension
at most $d-w<d$. Every candidate $g$ uses these same fiber
comparisons.

It remains to combine the fiber maps. For $w=1$, there are at most
two choices for $g$. For each, we use \Cref{lem:glue} on the pairs
$F_{\vect{y}},F'_{g\vect{y}}$. For $w\ge2$, we handle several possible maps $g$ at once.
By \Cref{lem:balanced-subgroup}, we can find a subgroup
$H\le\Aut(Y)$ of index $2^{O(w)}$ that preserves both summands
of an orthogonal decomposition
\[
  E=E_1\oplus E_2,\qquad \dim E_1,\dim E_2\le 2w/3.
\]
Since $\Iso(Y,Y')$ is a coset of $\Aut(Y)$, it splits into
$[\Aut(Y):H]$ cosets of the form $tH$. Fix one such coset.
Every $g\in tH$ sends $E_1$ onto $tE_1$ and $E_2$ onto $tE_2$.
Thus, if $\vect{y}=\vect{a}+\vect{b}$ with $\vect{a}\in E_1$ and $\vect{b}\in E_2$, the two
components of $g\vect{y}$ in $E'=tE_1\oplus tE_2$ are $g\vect{a}$ and $g\vect{b}$.
In particular, an isometry inducing $g$ must send all fibers
$F_{\vect{a}+\vect{b}}$ with the same first component $\vect{a}$ to fibers with the
same first component $g\vect{a}$.

We therefore group the fibers by their first component. Write
\[
  X_{\vect{a}}=\{\vect{x}\in X:\pi_{E_1}\vect{x}=\vect{a}\},\qquad
  X'_{\vect{a}'}=\{\vect{x}'\in X':\pi_{tE_1}\vect{x}'=\vect{a}'\}.
\]
First fix a pair $X_{\vect{a}},X'_{\vect{a}'}$ of equal size. Within this pair,
only the second components vary. A match $\vect{b}\mapsto \vect{b}'$ pairs
$F_{\vect{a}+\vect{b}}$ with $F'_{\vect{a}'+\vect{b}'}$, for which we already have the coset
$\Iso(F_{\vect{a}+\vect{b}},F'_{\vect{a}'+\vect{b}'})$. We recursively combine these stored
cosets using the possible maps $\{g|_{E_2}:g\in tH\}$ on the
second component. This gives a possibly empty coset of isometries
from $X_{\vect{a}}$ to $X'_{\vect{a}'}$.

Once we have these cosets for all pairs $X_{\vect{a}},X'_{\vect{a}'}$ of equal
size, we treat each $X_{\vect{a}}$ as a single piece. We now recurse on
the first component, using the maps $\{g|_{E_1}:g\in tH\}$ to
match the pieces and the cosets just computed to combine their
isometries. The two recursive calls use projected coordinates of
dimensions $\dim E_2$ and $\dim E_1$, respectively, both at most
$2w/3$.

To see why this recovers every $u\in\Iso(X,X')$, take $g=u|_E$
and consider the coset $tH$ containing $g$. The first stage
retains the restriction of $u$ to each $X_{\vect{a}}$, since
$uF_{\vect{a}+\vect{b}}=F'_{g\vect{a}+g\vect{b}}$. The second stage retains $u$ itself,
since $uX_{\vect{a}}=X'_{g\vect{a}}$. Conversely, \Cref{lem:assembly} returns
only isometries $u$ carrying $X$ onto $X'$. Although different
pairs $X_{\vect{a}},X'_{\vect{a}'}$ may admit different maps on $E_2$, every
such $u$ satisfies $\pi_{E'}u=(u|_E)\pi_E$. Hence its action
on every fiber is given by the same map $u|_E$. Merging the
results over all cosets $tH$ therefore gives a compact description
of $\Iso(X,X')$ by \Cref{cor:assembly-exact}.

\paragraph{Extending Isometries to the Full Lattice}
We return to the second question. Comparing $X=\Min(\lat{K})$ with
$X'=\Min(\lat{K}')$ gives $C=\Iso(X,X')$ on their spans. The lattice
$\Z X$ may be a proper sublattice of $\lat{K}\cap V$, but every isometry
from $\lat{K}$ onto $\lat{K}'$ restricts to an element of $C$. With
$\lat{J}=\pi_{V^\perp}\lat{K}$ and $T=\Iso(\lat{J},\lat{J}')$, we therefore have
\[
  \Iso(\lat{K},\lat{K}')=\mathsf{Filter}(C\oplus T;\lat{K},\lat{K}')
  =\{u\in C\oplus T:u\lat{K}=\lat{K}'\}.
\]
How do we impose $u\lat{K}=\lat{K}'$ on a coset given by a representative and
generators? Let $\Vor(\lat{K})$ be the set of signed Voronoi-relevant
vectors of $\lat{K}$. These vectors generate $\lat{K}$, and every isometry $u$
satisfies $u\Vor(\lat{K})=\Vor(u\lat{K})$. Hence
\[
  u\lat{K}=\lat{K}' \quad\Longleftrightarrow\quad
  u\Vor(\lat{K})=\Vor(\lat{K}').
\]
For a rank-$r$ lattice of input bit length $b_{\lat{K}}$, there are at most
$2(2^r-1)$ such vectors, and we can list them in deterministic
$2^{O(r)}\operatorname{poly}(b_{\lat{K}})$ time~\cite{STOC:MicVou10}.

Write $C\oplus T=aG$ when the candidate coset is nonempty, and put
$P=\Vor(\lat{K})$ and $P'=\Vor(\lat{K}')$. The group $G$ preserves
the rank-$r$ lattice $(\Z X)\oplus \lat{J}$. By \Cref{lem:small-action},
we can compute a subgroup $H\le G$ of index $2^{O(r)}$ and a faithful
action $\sigma:H\hookrightarrow\operatorname{Sym}(\Omega)$ with $|\Omega|=O(r)$.
For each left coset $gH$, we must find the $h\in H$ satisfying
\[
  hP=P_g,\qquad P_g=(ag)^{-1}P'.
\]
Fix a representative $\vect{v}_0$ in each $H$-orbit meeting either side.
For a vector $\vect{v}$ in that orbit, use the coset
$C_{\vect{v}}=\{h\in H:h\vect{v}=\vect{v}_0\}$ to represent $\vect{v}$. Distinct vectors in
the orbit have disjoint cosets, and $C_{\eta \vect{v}}=C_{\vect{v}}\eta^{-1}$
for every $\eta\in H$. Thus the action on vectors is determined by
the action on these cosets. Applying $\sigma$ gives both sets of cosets
the same permutation domain $\Omega$.
With the orbit labels fixed and the allowed permutations restricted
to $\sigma(H)$, we apply the canonization algorithm of Schweitzer and
Wiebking~\cite{STOC:SchWie19} to the two encodings. If their canonical
forms differ, this coset gives no solution. If they agree and
$\ell,\ell'$ are canonical labelings of the source and target, then
the unique $h_g\in H$ satisfying $\sigma(h_g)=(\ell')^{-1}\ell$
maps $P$ onto $P_g$.
The source labeling coset also gives generators for the stabilizer
$H_P=\{h\in H:hP=P\}$ (\Cref{cor:records}).

If every coset $gH$ gives an empty result, no candidate extends.
Otherwise, for each successful coset let $u_g=ag h_g$ be the map
just found. All solutions in $agH$ then form the coset $u_gH_P$.
Fix one of the successful maps $u_*$. Generators for $H_P$ together
with the maps $u_*^{-1}u_g$ generate $\Aut(\lat{K})$. Thus we obtain
$\Iso(\lat{K},\lat{K}')=u_*\Aut(\lat{K})$ in $2^{O(r)}\operatorname{poly}(b)$ bit
operations for explicit input length $b$ (\Cref{thm:filter}).

The same computation gives the compact coset promised in the
neighborhood comparison. There the candidate group preserves the
rank-$d$ lattice
\[
  \left(\sum_{i=1}^k\Z\bigl(\{\vect{z}_i\}\cup N_{\vect{z}_i}\bigr)\right)
  \oplus \pi_{U^\perp}(\Z X).
\]
Take $P=X$ and $P'=X'$, giving each prescribed pair $\vect{z}_i,\vect{z}'_i$ its
own color. The result consists exactly of the candidates satisfying
$uX=X'$ and $u\vect{z}_i=\vect{z}'_i$ for every $i$.

\paragraph{Algorithm and Running Time}
In \Cref{alg:lip} we index the input Gram matrices by
$\mat{G}_0=\mat{G}$ and $\mat{G}_1=\mat{G}'$. For common rank $D$,
the algorithm first projects the two lattices and then extends the
isometries in reverse order.
At step $i$ of the forward pass, let
$X_{i,j}=\Min(\lat{K}_{i,j})$ and $V_{i,j}=\Q X_{i,j}$.
We compare the two triples
$\shellsignature(\lat{K}_{i,j})=(\lambda_1(\lat{K}_{i,j})^2,|X_{i,j}|,\dim V_{i,j})$
and compute $C_i=\Iso(X_{i,0},X_{i,1})$ on the shortest-vector spans.
If $W_{i,j}=\bigoplus_{k<i}V_{k,j}$ is the sum of the spans removed
so far, the current lattice and its rank are
\begin{equation}\label{eq:chain}
  \lat{K}_{i,j}=\pi_{W_{i,j}^{\perp}}\lat{L}_{\mat{G}_j},\qquad
  \rk \lat{K}_{i,j}=D-\dim W_{i,j}.
\end{equation}
Each projection removes at least one dimension. Thus one rank-$D$
lattice call compares at most $D$ pairs of shortest-vector sets,
all with the same parameter $D$.

The backward pass starts with the unique isometry in rank zero.
Given the coset $T_{i+1}$ for the projected lattices, we retain
the maps $u\in C_i\oplus T_{i+1}$ satisfying $u\lat{K}_{i,0}=\lat{K}_{i,1}$.
By \Cref{lem:lift}, these maps form $T_i=\Iso(\lat{K}_{i,0},\lat{K}_{i,1})$.
Any failed test certifies that the input lattices are nonisomorphic.
Otherwise the last step returns $T_0=\Iso(\mat{G}_0,\mat{G}_1)$.

\begin{widealgorithm}[htbp]
\caption{Compact lattice isomorphism}\label{alg:lip}
\begin{algorithmic}[1]
\Require Positive definite rational Gram matrices $\mat{G}_0,\mat{G}_1$ in integral bases.
\Ensure $\varnothing$, or $(\mat{U},S)$ with $\mat{U}\in\Iso(\mat{G}_0,\mat{G}_1)$ and $\langle S\rangle=\Aut(\mat{G}_0)$.
\If{$\rk \mat{G}_0\ne\rk \mat{G}_1$} \State \Return $\varnothing$ \EndIf
\State $D\gets\rk \mat{G}_0$, \quad $i\gets0$, \quad $(\lat{K}_{0,0},\lat{K}_{0,1})\gets(\lat{L}_{\mat{G}_0},\lat{L}_{\mat{G}_1})$.
\While{$\rk \lat{K}_{i,0}>0$}
  \For{$j\in\{0,1\}$}
    \State $X_{i,j}\gets\Min(\lat{K}_{i,j})$, \quad $V_{i,j}\gets\Q X_{i,j}$
      \Comment{\footnotesize\Cref{lem:min-shell}}
  \EndFor
  \If{$\shellsignature(\lat{K}_{i,0})\ne\shellsignature(\lat{K}_{i,1})$} \State \Return $\varnothing$ \EndIf
  \State $C_i\gets\mathsf{Shell}_D(X_{i,0},X_{i,1})$
    \Comment{\footnotesize\Cref{lem:shell-quantile,lem:shell-cut}, \Cref{prop:recursion}}
  \If{$C_i=\varnothing$} \State \Return $\varnothing$ \EndIf
  \For{$j\in\{0,1\}$}
    \State $\lat{K}_{i+1,j}\gets\pi_{V_{i,j}^{\perp}}\lat{K}_{i,j}$.
  \EndFor
  \State $i\gets i+1$.
\EndWhile
\State $t\gets i$, \quad $T_t\gets\{\mathrm{id}_0\}$.
\For{$i=t-1,t-2,\ldots,0$}
  \State $T_i\gets\mathsf{Filter}(C_i\oplus T_{i+1};\lat{K}_{i,0},\lat{K}_{i,1})$
    \Comment{\footnotesize $u\lat{K}_{i,0}=\lat{K}_{i,1}$ (\Cref{lem:lift}, \Cref{thm:filter})}
  \If{$T_i=\varnothing$} \State \Return $\varnothing$ \EndIf
\EndFor
\State \Return $T_0$ in the input bases.
\end{algorithmic}
\end{widealgorithm}

The upper part of \Cref{fig:lip-recursion} expands each call to $\mathsf{Shell}_D$
in the \cite{SODA:HavReg14} projection sequence. A centered level or fiber re-enters
$\mathsf{Shell}_D$ with the same $D$ and a smaller point-set dimension.
The new set may take either branch of the subspace test. Each lattice
call of rank $r$ starts a new projection sequence with $D=r$.
The lower part shows how the backward pass combines $C_i$ with $T_{i+1}$
to compute $T_i$.

\begin{widefigure}[htbp]
\centering
\input{recursion}
\caption{Dotted arrows return to $\mathsf{Shell}_D$ on centered levels or fibers.
Dashed arrows start new lattice calls. The chosen neighborhoods span $U$.}
\label{fig:lip-recursion}
\end{widefigure}

Within a rank-$D$ lattice call, the exact-level steps in size range $h$
contribute $O(h+\sqrt{Dh\log(2+D/h)})$ to the logarithmic branching
cost along a path. This sums to $O(D)$ over the powers of two $h\le D\log 3$.
The sum of the logarithmic fiber size ratios is at most the total drop
in $\log A$, and $k\log A=O(d)$ bits suffice to specify the center images.
Thus at most $2^{O(D)}$ branches reach
a leaf or a new lattice call (\Cref{lem:shell-budget}). Along any
path the successive positive lattice ranks satisfy
\[
  D_0=n,\qquad D_{i+1}\le \tfrac23D_i,\qquad
  \sum_i D_i\le n\sum_{i\ge0}(2/3)^i=3n.
\]
This gives $2^{O(n)}$ leaves. Each centered point-set call lowers the
dimension, so the tree has depth $O(n)$ and $2^{O(n)}$ nodes in total.
For input bit length $b$, all local inputs have length at most
$2^{O(n)}(b+1)$ by \Cref{lem:shell-heights}. The work per node,
including filtering and fiber assembly, is $2^{O(D)}$ times a
polynomial in this length. The total deterministic bit complexity is
$2^{O(n)}\operatorname{poly}(b)$ (\Cref{thm:cost}).
\section{Rational Lattices and Isometries}\label{sec:geometry}
A rational Euclidean space $V$ is a finite-dimensional $\Q$-vector space
with a positive definite symmetric $\Q$-bilinear form. A lattice
$\lat{K}$ in $V$ is the integer span of a basis of $V$.
For a finite set $P\subseteq V$ we have
\[
  \Q P=\sum_{\vect{p}\in P}\Q\vect{p},\qquad
  \Z P=\sum_{\vect{p}\in P}\Z\vect{p}.
\]
The latter is a lattice in $\Q P$ since a common denominator puts it
inside a scaled integer lattice. For a subspace or a nonempty affine
subspace $W$, let $\pi_W$ denote orthogonal projection onto $W$.

For finite point sets or lattices $X,X'$, the maps in $\Iso(X,X')$
act on the rational spans. In lattice bases, we identify such a map
$u$ with its matrix $\mat{A}_u$. Thus $\Iso(\mat{G},\mat{G}')$ in
\eqref{eq:transport} is the matrix representation of
$\Iso(\lat{L}_{\mat{G}},\lat{L}_{\mat{G}'})$.
A compact coset is either $\varnothing$ or $aG$ given by a representative
$a$ and generators for the finite source group $G$. Composition acts on
the left. For cosets on orthogonal summands we write
$C\oplus T=\{c\oplus t:c\in C,\ t\in T\}$.

\subsection{Arithmetic and Shortest Shells}
For $z=p/q$ in lowest terms, $q>0$, put
$\operatorname{ht}(z)=\lceil\log(2+\max\{|p|,q\})\rceil$ and
take the maximum entry height for a matrix.
\begin{lemma}[Basic Arithmetic bounds]\label{lem:coordinates}
Suppose the input rational matrices, including the ambient Gram matrix,
have altogether at most $m$ entries, each of height at most $H$.
Rational image and kernel bases, bases for an integer column span and for
its intersection with a rational subspace, and rational orthogonal
projectors can be computed in polynomial bit time. The output entries
have height $m^{O(1)}(H+1)$.
\end{lemma}
\begin{proof}
A common denominator $q$ satisfies $\log q\le mH$. For a cleared
integer matrix $\mat{B}$ and index sets $I,J$ of size $r$, we have
\[
 |\det \mat{B}_{I,J}|\le r^{r/2}\|\mat{B}\|_{\max}^{r}.
\]
Echelon bases and coordinates therefore obey the claimed bound by Cramer's
rule. In coordinates with metric $\mat{G}$, the projector onto the column span
of a full-column-rank $\mat{A}$ is
\begin{equation}\label{eq:projection}
 \mat{P}_{\mat{A}}=\mat{A}(\mat{A}^{\transpose}\mat{G}\mat{A})^{-1}\mat{A}^{\transpose}\mat{G}.
\end{equation}
For the cleared integer column lattice $\lat{K}$, choose a coordinate
projection $p$ onto $r=\rk\lat{K}$ rows inducing an injection on
$\Q\lat{K}$. If $\mat{B}_0$ is a nonsingular submatrix on these rows, then
$[\Z^r:p\lat{K}]\le|\det \mat{B}_0|$. The diagonal entries of a Hermite
basis of $p\lat{K}$ multiply to this index and bound its reduced
off-diagonal entries. Lift through $p|_{\Q\lat{K}}$ and divide by $q$.
For a section, express its defining rational equations in integral lattice
coordinates and take their integral kernel. If $\mat{E}$ is an echelon
basis matrix for the rational kernel of dimension $s$, the row selector
$\mat{P}$ for its free coordinates satisfies $\mat{P}\mat{E}=\mat{I}_s$.
For a common denominator
$c$ of $\mat{E}$, the projected integral kernel contains $c\Z^s$. This bounds its index
and its Hermite basis by the same minor estimate. Polynomial-time
integer normal forms compute the required lattices \cite{normalforms}.
\end{proof}

\begin{lemma}[Computing the shortest shell]\label{lem:min-shell}
Let $\lat{K}$ be a rank-$r$ lattice given by a rational Gram matrix of bit
length $b_{\lat{K}}$. With $\Min(\{\vect{0}\})=\varnothing$ in rank zero,
a deterministic algorithm lists $\Min(\lat{K})$ in the given basis using
$2^{O(r)}\operatorname{poly}(b_{\lat{K}})$ bit operations~\cite{STOC:MicVou10}.
Moreover, $|\Min(\lat{K})|\le 3^r$.
\end{lemma}

\begin{lemma}[Lifting through a shortest span]\label{lem:lift}
For lattices $\lat{K},\lat{K}'$ of equal positive rank $r$ with matching signatures,
put $X=\Min(\lat{K})$, $V=\Q X$, and $\lat{J}=\pi_{V^\perp}\lat{K}$.
Use primes for the corresponding objects of $\lat{K}'$.
Then
\begin{equation}\label{eq:lift}
 \Iso(\lat{K},\lat{K}')=\mathsf{Filter}\bigl(\Iso(X,X')\oplus\Iso(\lat{J},\lat{J}');\lat{K},\lat{K}'\bigr).
\end{equation}
Given the two factor cosets, \eqref{eq:lift} is computable in
$2^{O(r)}\operatorname{poly}(b)$ bit operations for explicit input length $b$.
\end{lemma}
\begin{proof}
For $u\in\Iso(\lat{K},\lat{K}')$ we have $uX=X'$, $uV=V'$ and
$u\pi_{V^\perp}=\pi_{(V')^\perp}u$. Its restrictions belong to the two
factors. Conversely a pair in the product acts isometrically on the whole
orthogonal sum, and the lattice test is exactly $u\lat{K}=\lat{K}'$. The source group
of the product preserves the reference lattice $\Z X\oplus \lat{J}$. Apply
\Cref{thm:filter} with this reference lattice when both factors are nonempty.
\end{proof}

\begin{figure}[htbp]
\centering
\input{rows}
\caption{The two lattices have the same shortest vectors (diamonds) and the
same vertical projection $3\Z$. On the shaded row $y=3$, the first coordinate
is odd in $\lat{K}$ and even in $\lat{K}'$. The circle and cross mark
$(1,3)$, which belongs only to $\lat{K}$.}
\label{fig:rows}
\end{figure}
\begin{example}[Equal projected data]\label{ex:parity}
In the standard plane take $\lat{K}=\Z(2,0)+\Z(1,3)$ and
$\lat{K}'=\Z(2,0)+\Z(0,3)$. A vector outside the first coordinate line has
length at least $3$ in either lattice. Thus $X=X'=\{\pm(2,0)\}$ and
$\lat{J}=\lat{J}'=\Z(0,3)$. The product in \eqref{eq:lift} contains the four maps
$u_{\epsilon,\delta}(x,y)=(\epsilon x,\delta y)$ with
$\epsilon,\delta\in\{\pm1\}$. Yet $u_{\epsilon,\delta}(1,3)
=(\epsilon,3\delta)\notin \lat{K}'$ for every choice. Identify the vertical projection with $\pi(x,y)=y$.
The fibers at height $3j$ are
\[
   \lat{K}\cap\pi^{-1}(3j)=(2\Z+j)\times\{3j\},\qquad
   \lat{K}'\cap\pi^{-1}(3j)=2\Z\times\{3j\}.
\]
When $j$ is odd, the first coordinates in these two fibers have opposite
parity (\Cref{fig:rows}).
\end{example}

\subsection{Centering and Gluing}
\begin{lemma}[Centering a spherical subset]\label{lem:center}
Let $F$ be a nonempty finite subset of a sphere about zero.
Choose $\vect{x}_0\in F$ and put $T_F=\Q(F-F)$ and
$\vect{o}_F=(\mathrm{id}-\pi_{T_F})\vect{x}_0$. Then $\vect{o}_F$ is the unique point of
$\aff F\cap T_F^\perp$ and $\Q(F-\vect{o}_F)=T_F$.
For two such sets the transporter is empty if their center norms differ.
For equal center norms, extension gives a bijection
\[
 \Iso(F-\vect{o}_F,F'-\vect{o}_{F'})\xrightarrow{\sim}\Iso(F,F').
\]
\end{lemma}
\begin{proof}
The equations $\aff F=\vect{x}_0+T_F=\vect{o}_F+T_F$ and $\vect{o}_F\perp T_F$ prove uniqueness.
The differences $(\vect{x}-\vect{o}_F)-(\vect{x}_0-\vect{o}_F)$ span $T_F$ and all $\vect{x}-\vect{o}_F$ belong to
$T_F$. Any isometry of the original sets sends the unique center to its
counterpart. Conversely, for $f$ on the centered sets define
\[
 \widetilde f(\vect{v}+a \vect{o}_F)=f(\vect{v})+a \vect{o}_{F'},\qquad \vect{v}\in T_F,\ a\in\Q.
\]
The summands are orthogonal and the center norms agree, including when
both center vectors vanish. The extension is a well-defined isometry. It
maps $F$ onto $F'$ and is uniquely determined on their spans.
\end{proof}

\begin{lemma}[Gluing specified pieces]\label{lem:glue}
Let finite sets $P_i,P_i'$ in ambient dimensions at most $d$ be given for
$1\le i\le k$, together with compact cosets $C_i\subseteq\Iso(P_i,P_i')$
or empty sets. Write $V_i=\Q P_i$, $V=\sum_iV_i$ and define
the primed spaces likewise. In $2^{O(d)}\operatorname{poly}(b)$ bit
operations one can compute the compact set
\[
 \{f:V\xrightarrow{\sim}V'\text{ isometric}: f|_{V_i}\in C_i
                                      \text{ for all }i\},
\]
where $b$ is the total explicit input length.
\end{lemma}
\begin{proof}
For two pieces use the external orthogonal sum $V_1\oplus V_2$ with
reference lattice $\Z P_1\oplus\Z P_2$. In $C_1\oplus C_2$ compare
the ordered records $((\vect{x},\vect{0}),(\vect{0},\vect{y}))$, with color $\langle \vect{x},\vect{y}\rangle$,
for $\vect{x}\in P_1$, $\vect{y}\in P_2$, to the primed records by \Cref{cor:records}.
A surviving $(f_1,f_2)$ preserves all cross products on $V_1\times V_2$
by bilinearity. For $a(\vect{v},\vect{w})=\vect{v}+\vect{w}$ and $a'(\vect{v}',\vect{w}')=\vect{v}'+\vect{w}'$ this gives
\[
 \|a'(f_1\vect{v},f_2\vect{w})\|^2
 =\|\vect{v}\|^2+2\langle \vect{v},\vect{w}\rangle+\|\vect{w}\|^2=\|a(\vect{v},\vect{w})\|^2.
\]
Hence $(f_1\oplus f_2)\ker a=\ker a'$ by positive definiteness and
invertibility. There is a unique isometry $f$ satisfying
$f\circ a=a'\circ(f_1\oplus f_2)$, onto because its image contains both
target spans. Conversely, restriction of a required $f$ yields precisely
such a pair. For a surviving coset $(f_1,f_2)H$, the group $H$ preserves the
source cross products. Its elements therefore descend through $a$ to
source automorphisms. Uniqueness in the identity above gives
$\overline{(f_1,f_2)h}=f\circ\bar h$ for $h\in H$, so descending one
representative and the source generators computes the full coset.

For $k=0$ return $\{\mathrm{id}_0\}$. Any empty constraint forces an empty
answer. Otherwise combine the first $j$ sets with $P_{j+1}$, using their
union as the point list for the first factor. Each external sum has
dimension at most $2d$ and each pair list has length at most $b^2$.
At each return record the images of a basis chosen from the original point
lists. These images are target points, so their coordinates give a matrix
of height polynomial in $b$ by \Cref{lem:coordinates}, independently of $j$.
The source action is faithful on its point union. A subgroup of a permutation
group of degree at most $b$ needs at most $\log(b!)$ generators by
successive strict enlargement. Permutation-group membership discards the
redundant generators. Iterating at most $k-1$ times gives the bound.
\end{proof}
\section{Isometries of Shortest Shells}
\label{sec:shell}

The finite subproblem takes a pair of spanning sets of points
$X\subseteq V$, $X'\subseteq V'$ and a positive integer $D$.
For each nonempty set we require
\begin{equation}
 \label{eq:shell-input}
 \begin{aligned}
  &\vect{0}\in\aff X,\qquad d=\dim V\le D,\\
  &\|\vect{x}\|=\rho\quad(\vect{x}\in X),\qquad
   \|\vect{x}-\vect{y}\|\ge\rho\quad(\vect{x},\vect{y}\in X,\ \vect{x}\ne \vect{y}).
 \end{aligned}
\end{equation}
The output is the compact coset $\Iso(X,X')$. The block parameter
$D$ is the rank of the lattice call that produced the original shortest
shell. A shortest shell satisfies \eqref{eq:shell-input} by central
symmetry and the definition of the minimum. We fix $D$ across all
finite descendants.

For a nonempty subset $F\subseteq X$, recall from \Cref{lem:center} that
$T_F=\Q(F-F)$ and $\vect{o}_F=\pi_{\aff F}(\vect{0})$.
Then $\Q F=T_F\oplus\Q \vect{o}_F$ orthogonally and
$\|\vect{x}-\vect{o}_F\|^2=\rho^2-\|\vect{o}_F\|^2$ for $\vect{x}\in F$.
Translation preserves all pairwise distances, and the new radius is at
most $\rho$. Thus $F-\vect{o}_F$ again satisfies \eqref{eq:shell-input}.
The recursive comparison uses these inherited geometric conditions even
when a centered subset is no longer the full set of shortest vectors of
any lattice.
For nonempty $F\subseteq X$ and $F'\subseteq X'$, write
$\mathsf{Center}_D(F,F')$ for the following operation. Return
$\varnothing$ for unequal sizes or unequal squared center norms.
Otherwise call $\mathsf{Shell}_D(F-\vect{o}_F,F'-\vect{o}_{F'})$ and extend each resulting
map by $\vect{o}_F\mapsto \vect{o}_{F'}$ on the orthogonal center line. By
\Cref{lem:center} this gives exactly $\Iso(F,F')$ on the original spans.

\subsection{Threshold Decay on Exact Levels}
For $A=|X|\ge2$, let $h$ be the unique power of two satisfying
$2^h\le A<2^{2h}$. Define
\[
  g(D)=\max\{8,\lceil\log(2D)\rceil^3\}.
\]
When $h\ge g(D)$ set $B=2^{h/4}\in[2,A-1]$ and
$t(\vect{x},\vect{y})=\langle \vect{x},\vect{y}\rangle/\rho^2$. For $\vect{z}\in X$ put
$n_{\vect{z}}(a)=|\{\vect{x}\in X\setminus\{\vect{z}\}:t(\vect{z},\vect{x})\ge a\}|$. Define
\begin{equation}
 \label{eq:shell-quantile}
 s_h(X)=\max\{a\in\R:\max_{\vect{z}\in X} n_{\vect{z}}(a)\ge B\}.
\end{equation}
This maximum is an entry of the normalized Gram matrix.
Write $s=s_h(X)$. For $\vect{z}\in X$, its level at $a$ and its
neighborhood are
\[
 F_{\vect{z},a}=\{\vect{x}\in X\setminus\{\vect{z}\}:t(\vect{z},\vect{x})=a\},
 \qquad N_{\vect{z}}=\bigcup_{a\ge s} F_{\vect{z},a}.
\]
The eligible centers form the set $Z=\{\vect{z}\in X:|N_{\vect{z}}|\ge B\}$.
Put $U_{\vect{z}}=\Q(\{\vect{z}\}\cup N_{\vect{z}})$ for $\vect{z}\in Z$. Thus $Z\ne\varnothing$,
and each point of $X$ has fewer than $B$ neighbors of correlation
strictly greater than $s$. These definitions include all ties.

\begin{lemma}[Correlation quantile]\label{lem:shell-quantile}
For $h\ge g(D)$, each $\vect{z}\in Z$ satisfies $\dim U_{\vect{z}}\ge\log_3 B$.
The quantile is positive in this range for every $D$. There exist
absolute constants $c>0,D_{\min}$ such that, for $D\ge D_{\min}$,
\begin{equation}
 \label{eq:shell-code}
 c\sqrt{\frac{h}{D\log(2+D/h)}}\le s\le\tfrac12 .
\end{equation}
For any $F\subseteq X$ in the same window $h$, put
$s_F=s_h(F-\vect{o}_F)$. Then $s_F\le s$.
If moreover $F=F_{\vect{z},a}$ for $a\ge s$, then
\begin{equation}
 \label{eq:shell-drop}
 0<s_F\le\frac{s-a^2}{1-a^2}\le\frac{s}{1+s}.
\end{equation}
In particular the reciprocal threshold satisfies
\begin{equation}\label{eq:level-potential}
  \frac1{s_F}-\frac1s\ge1 .
\end{equation}
\end{lemma}
\begin{figure}[htbp]
\centering
\input{angular-level}
\caption{The left panel shows an oblique view of the four points in
$F=F_{\vect{z},1/2}$ for $\vect{z}=(1,1,0)$. The plane
$H=\{\vect{v}\in\R^3:\langle\vect{z},\vect{v}\rangle=1\}$ cuts this level
out of the shortest shell of $\lat{D}_3=\{\vect{v}\in\Z^3:\sum_i v_i\text{ is even}\}$.
The angle subtended by $\vect{x}=(1,0,1)$ and $\vect{y}=(0,1,1)$ increases
as the vertex moves from $\vect{0}$ (dashed) to $\vect{o}_F=\vect{z}/2$ (solid).
This twelve-point shell is a base case. The right panel shows the bounds for
a large shell in window $h$. Starting at $P_0$, the reciprocal threshold
lies in the shaded region $P_0+j\le P\le M_h$ after $j$ internal exact-level
steps. These steps contribute at most $j(1+6h)$ to the logarithmic cost
in \eqref{eq:window-charge}.}
\label{fig:angular-level}
\end{figure}
\begin{proof}
Any $m$ points of separation $\lambda$ on a sphere of radius
$\rho\le\lambda$ have $m\le3^r$ in affine dimension $r$. Indeed
the open balls of radius $\lambda/2$ about them in their affine
span are disjoint and fit in a ball of radius $\rho+\lambda/2$.
This proves the neighborhood dimension bound and $\log A\le d\log3\le D\log3$.
For distinct $\vect{x},\vect{y}\in X$ we have
$t(\vect{x},\vect{y})=1-\|\vect{x}-\vect{y}\|^2/(2\rho^2)\le1/2$. The graph joining
pairs with $t>s$ has maximum degree at most $B-1$. Greedy deletion
gives $m\ge A/B$ unit directions with pairwise inner products at
most $s$, hence $\log m\ge3h/4$. If $s\le0$, the off-diagonal entries
of their Gram matrix $\mat{T}=(t_{ij})$ satisfy $t_{ij}^2\le-t_{ij}$.
As $\sum_{i,j}t_{ij}$ is the squared norm of the sum of the directions,
\[
 \|\mat{T}\|_F^2\le m-\sum_{i\ne j}t_{ij}\le2m,\qquad
 m^2=(\operatorname{tr}\mat{T})^2\le D\|\mat{T}\|_F^2 .
\]
This contradicts $\log m\ge3h/4>\log(2D)$ when $h\ge g(D)$.

We give the spherical code estimate used to lower-bound $s$.
If $D^{-1/2}\le u\le1/4$ and $m$ unit vectors in dimension $D$
have pairwise inner products at most $u$, then
\[
 \log m=O\bigl(Du^2\log(2/u)+\log^2(2D)\bigr).
\]
Indeed let $t_{ij}$ be their Gram entries and
$k=\lceil16eDu^2+4\log(1/u)+2\rceil$. The matrix
$\mat{T}_k=(t_{ij}^k)$ is a Gram matrix of symmetric tensors of rank at most
$q=\binom{D+k-1}{k}$. Write $\vect{v}_i$ for the unit directions. The odd
tensor power controls the negative entries, since
\[
 \sum_{i,j}t_{ij}^{2k-1}
   =\left\|\sum_i \vect{v}_i^{\otimes(2k-1)}\right\|^2\ge0 .
\]
Thus $\sum_{t_{ij}<0}|t_{ij}|^{2k-1}\le m+m^2u^{2k-1}$.
For even powers use $|t_{ij}|\le1$ on the negative entries
and $t_{ij}\le u$ on the positive off-diagonal entries. This yields
\begin{align*}
 \|\mat{T}_k\|_F^2&\le 2m+2m^2u^{2k-1},\\
 m^2=(\operatorname{tr}\mat{T}_k)^2&\le q\|\mat{T}_k\|_F^2 .
\end{align*}
The binomial estimate gives
$q u^{2k}\le(e(D+k)u^2/k)^k\le4^{-k}$.
Indeed $eDu^2/k\le1/16$ and $eu^2\le e/16$.
Since $k\ge4\log(1/u)+2$, this gives $2qu^{2k-1}\le1/2$,
hence $m\le4q$. Finally
$\log q\le k\log(e(D+k)/k)=O(k\log(2/u))$,
as $k\ge16eDu^2$. In the assumed range $\log(2/u)=O(\log(2D))$,
giving the stated estimate.

Write $L=\log(2+D/h)$ and take $u=c\sqrt{h/(DL)}$.
For fixed sufficiently small $c$ and all sufficiently large $D$,
$D^{-1/2}\le u\le1/4$ throughout $g(D)\le h\le D\log3$.
Since $\log(2/u)=\log(2/c)+(\log(D/h)+\log L)/2$,
the first term of the code bound is $O(c^2(1+\log(1/c))h)$.
The second term is $o(h)$. If $s\le u$, choosing $c$ small gives
$\log m<3h/4$, a contradiction.

For $\vect{x},\vect{y}\in F$, \Cref{lem:center} gives the new normalized product
$(t(\vect{x},\vect{y})-v)/(1-v)$ with $v=\|\vect{o}_F\|^2/\rho^2$.
Here $v<1$ since the window contains at least two points. Put
$\phi_v(t)=(t-v)/(1-v)$. For $t\le1$ this function increases with $t$
and is nonincreasing in $v$, with $\phi_v(t)\le t$. For each $\vect{x}\in F$,
\[
 \bigl|\{\vect{y}\in F\setminus\{\vect{x}\}:\phi_v(t(\vect{x},\vect{y}))>\phi_v(s)\}\bigr|
 \le \bigl|\{\vect{y}\in X\setminus\{\vect{x}\}:t(\vect{x},\vect{y})>s\}\bigr|<B.
\]
The child uses the same $B$ in the same window. Its threshold is
therefore at most $\phi_v(s)\le s$, proving the subset claim.
On an exact level $\langle \vect{o}_F,\vect{z}\rangle=a\rho^2$, so Cauchy--Schwarz
gives $v\ge a^2\ge s^2$. Hence
$s_F\le\phi_{a^2}(s)\le\phi_{s^2}(s)=s/(1+s)$.
The positivity estimate for the child permits reciprocation.
\end{proof}

\subsection{Intrinsic Cuts or Span Growth}
\begin{lemma}[Subspace dichotomy]\label{lem:shell-cut}
Let $V$ be a rational space of dimension $d$ and
$(U_i)_{i=1}^m$ an unordered indexed family of rational subspaces. Put
$R=\sum_i\dim U_i>0$. A deterministic polynomial-time procedure
either returns a proper nonzero rational $W\subsetneq V$ carried to its
counterpart by every isomorphism of the families, or guarantees
\[
 \max_i\bigl(\dim(T+U_i)-\dim T\bigr)\ge R/(2m)
                \qquad(\dim T<d/2).
\]
For coordinate bases of entry height $H$, the returned $W$ has a basis of height
$(md)^{O(1)}(H+1)$.
\end{lemma}
\begin{proof}
Over the lattice of subspaces of $V$, consider
\begin{equation}
 \label{eq:star-deficiency}
 f(W)=d\sum_{i=1}^m\dim(U_i\cap W)-R\dim W,\qquad
 \delta=\max_{W\le V}f(W).
\end{equation}
For each $i$, $(U_i\cap W)+(U_i\cap T)\subseteq U_i\cap(W+T)$,
so the dimension formula gives
$f(W)+f(T)\le f(W+T)+f(W\cap T)$.
The maximizers are therefore closed under intersection. A maximizer
of minimum dimension lies in every maximizer. Denote it by $W_*$.

To compute $W_*$, take $P_0=\bigoplus_i U_i^{\oplus d}$ and
$Q_0=V^{\oplus R}$, both of dimension $N=dR$. Let $\mathcal A$
be the span of the block maps $P_0\to Q_0$ with one nonzero block,
an inclusion $U_i\hookrightarrow V$ from one copy of $U_i$ to one
copy of $V$. Write $\mathcal A(P)=\sum_{a\in\mathcal A}a(P)$.
For $P\le P_0$ and $W\le V$ define the order-preserving maps
\[
 \alpha(P)=\sum_{i=1}^m\sum_{j=1}^d\operatorname{pr}_{i,j}(P)\le V,
 \qquad
 \beta(W)=\bigoplus_{i=1}^m(U_i\cap W)^{\oplus d}\le P_0,
\]
where $\operatorname{pr}_{i,j}$ projects onto copy $j$ of $U_i$.
Since each block can be placed in any output copy independently,
\begin{equation}
 \label{eq:star-image}
 \mathcal A(P)=\alpha(P)^{\oplus R},\qquad P\subseteq\beta(\alpha(P)).
\end{equation}
Indeed, all components of $P$ lie in $\alpha(P)$, giving the inclusion.
Conversely $\alpha(\beta(W))=\sum_i(U_i\cap W)\subseteq W$.
Using $\dim\beta(W)=d\sum_i\dim(U_i\cap W)$, we get
\begin{align*}
 \dim P-\dim\mathcal A(P)&\le f(\alpha(P)),\\
 f(W)&\le\dim\beta(W)-\dim\mathcal A(\beta(W)).
\end{align*}
Equality in the first bound requires $P=\beta(\alpha(P))$.
Equality in the second requires $W=\alpha(\beta(W))$ since $R>0$.
Thus the maxima coincide and $\alpha,\beta$ are inverse on the
maximizers. In particular $\alpha$ sends the least maximizer of
$\dim P-\dim\mathcal A(P)$ to $W_*$.

Clear denominators separately in each inclusion matrix. Its scaled
entries have absolute value at most $M$ with
$\log(2M)=O(d^2(H+1))$. The matrix space over $\mathbb{C}$ is unchanged
by these scalings. The least maximizer of $\dim P-\dim\mathcal A(P)$
is computable in polynomial bit time. Indeed, let $r$ be the
non-commutative rank of $\mathcal A$. The deterministic algorithm
of~\cite[Thm.~1.5]{iqs18} constructs, in polynomial bit time over
$\Q$, a matrix of rank $rk$ in the blow-up
$\mathcal A\otimes M_k(\Q)$ for some $k\le r+1$, and the second
Wong sequence of this matrix yields the least
maximizer~\cite[Lemmas~6.3 and~6.6 of the
\href{https://arxiv.org/abs/2207.08311}{full version}]{SODA:FraSomGoe23}.
Its standard orthogonal projector has rational entries with common
denominator $\exp(O(N^5\log(2MN)))$~\cite[Thm.~3.14 of the
\href{https://arxiv.org/abs/2207.08311}{full version}]{SODA:FraSomGoe23}.
The columns of this projector span a rational maximizer of the
objective over complex subspaces. Sending their block components
through the original inclusions therefore gives the rational least
maximizer $W_*$. A projector has entry magnitudes at most one.
Choosing independent columns after applying the inclusions gives
the asserted height bound.

If $\delta>0$, then $\{\vect{0}\}\subsetneq W_*\subsetneq V$
since $f(\{\vect{0}\})=f(V)=0$ and every
isomorphism of the indexed families preserves the objective and
its least maximizer. If $\delta=0$, then for any $T\le V$,
\[
 \sum_i\bigl(\dim(T+U_i)-\dim T\bigr)
 =R-\sum_i\dim(U_i\cap T)\ge R(1-\dim T/d).
\]
Taking the maximum over $i$ proves the second alternative.
\end{proof}

\Cref{fig:intrinsic-cut} gives a small example of an intrinsic subspace.
In a basis for the triangular lattice and a perpendicular unit generator,
the squared norm is $i^2+ij+j^2+k^2$. Its value is one at the six planar
roots and at the two poles. Counting the inner products equal to $1/2$
distinguishes these two classes, so their spans are intrinsic.
The algorithm handles this eight-point shell by the base case below.

\begin{figure}[htbp]
\centering
\input{intrinsic-cut}
\caption{Shortest vectors of the orthogonal sum of a triangular lattice of
minimum length one and $\Z \vect{e}$, where $\|\vect{e}\|=1$. Joining pairs of inner
product $1/2$ gives a hexagon and two isolated points. Their line
$E=\Q \vect{e}$ is therefore invariant. Projection onto $E$ puts the six planar
points in $F_{\vect{0}}$ and each pole in its own fiber.}
\label{fig:intrinsic-cut}
\end{figure}

\subsection{The Shell Algorithm}
For a compact candidate coset $C$, two point sets $P,P'$, and
equally long tuples $\tuple{z},\tuple{z}'$, use the filter
\begin{equation}
 \label{eq:marked-filter}
 \Phi(C;P,P';\tuple{z},\tuple{z}')
 =\{u\in C:uP=P',\ u \vect{z}_i=\vect{z}'_i\text{ for every }i\}.
\end{equation}
Write $\Phi(C;P,P')$ for empty tuples. \Cref{cor:records}
computes this coset, giving each ordered mark its own color.
Write $\mathsf{LIP}(\lat{K},\lat{K}')$ for the call to \Cref{alg:lip} on two
lattices, and $\mathsf{Glue}((C_i)_i)$ for gluing named piece cosets on
their actual sum by \Cref{lem:glue}. An empty factor in a product or
in a gluing gives the empty coset. The following rules specify
$\mathsf{Shell}_D(X,X')$ in execution order.

\begin{enumerate}
\item\label{step:shell-base} \emph{Base cases.}
Reject unequal cardinalities. For $A=|X|\le1$, return the unique
zero-space map, since a centered singleton is $\{\vect{0}\}$.
Reject unequal dimensions or squared radii. For $h\ge g(D)$
compute $s_h(X),s_h(X')$ and reject unequal values. For $h<g(D)$
return the Gram-graph transporter as follows. Use the complete graph on $X$ with pair colors $\langle \vect{x},\vect{y}\rangle$.
A color-preserving bijection $b:X\to X'$ extends uniquely by
$\sum_{\vect{x}} c_{\vect{x}} \vect{x}\mapsto\sum_{\vect{x}} c_{\vect{x}} b(\vect{x})$ because equality of the two Gram
matrices gives equality of squared norms for every coefficient vector.
Encode each edge by a pair-incidence vertex with the common color name,
distinguishing point vertices. Use Babai's quasipolynomial-time
algorithm~\cite{STOC:Babai16} on the resulting colored graphs.
Successive individualization finds a representative if one exists.
At each level of a point stabilizer chain, test every possible image
of the next point and find a representative for each successful
image by the same search. Their union generates the source group and
requires only polynomially many decision calls.

\item\label{step:shell-setup} \emph{Branch selection.}
Now $s=s_h(X)=s_h(X')>0$.
Apply \Cref{lem:shell-cut} to $(U_{\vect{z}})_{\vect{z}\in Z}$ and
its counterpart. Reject a mismatch of alternatives or cut ranks.
If a cut $W$ is returned, put $w=\min(\dim W,d-\dim W)$.
Use Step~\ref{step:shell-bal} for $w>d/3$ and
Step~\ref{step:shell-small} for $w\le d/3$. If both cut objectives
vanish use Step~\ref{step:shell-star}.

\item\label{step:shell-bal} \emph{Two lattice calls.}
Set $\lat{K}_1=(\Z X)\cap W$ and $\lat{K}_2=\pi_{W^\perp}(\Z X)$,
and form $\lat{K}'_1,\lat{K}'_2$ likewise.
Return
\begin{equation}
 \label{eq:shell-balanced}
 \Phi\bigl(\mathsf{LIP}(\lat{K}_1,\lat{K}'_1)\oplus\mathsf{LIP}(\lat{K}_2,\lat{K}'_2);X,X'\bigr).
\end{equation}

\item\label{step:shell-small} \emph{One lattice call and its fibers.}
Let $E$ be the unique member of $\{W,W^\perp\}$ of dimension $w$.
Set $Y=\pi_E X$, $F_{\vect{y}}=X\cap(\vect{y}+E^\perp)$ for $\vect{y}\in Y$, and
\[
 C_Y=\Phi\bigl(\mathsf{LIP}(\Z Y,\Z Y');Y,Y'\bigr).
\]
If $C_Y=\varnothing$ return $\varnothing$. For each $(\vect{y},\vect{y}')\in Y\times Y'$
compute once
\begin{equation}
 \label{eq:shell-fibers}
 C_{\vect{y},\vect{y}'}=
 \begin{cases}
 \mathsf{Center}_D(F_{\vect{y}},F'_{\vect{y}'}) & |F_{\vect{y}}|=|F'_{\vect{y}'}|,\\
 \varnothing & \text{otherwise}.
 \end{cases}
\end{equation}
Return the coset from \Cref{lem:assembly} on the partitions
$(F_{\vect{y}})_{\vect{y}},(F'_{\vect{y}'})_{\vect{y}'}$, label coset $C_Y$, and array $(C_{\vect{y},\vect{y}'})$.

\item\label{step:shell-star} \emph{Spanning neighborhoods.}
Start with $U^{(0)}=\{\vect{0}\}$. Until $\dim U^{(j)}\ge d/2$, take the first
index in input order among the maximizers
\begin{equation}
 \label{eq:star-greedy}
 \vect{z}_{j+1}\in\underset{\vect{z}\in Z}{\arg\max}\,\dim(U^{(j)}+U_{\vect{z}}),
 \qquad U^{(j+1)}=U^{(j)}+U_{\vect{z}_{j+1}} .
\end{equation}
Write $k$ for the stopping index, $U=U^{(k)}$ and
$\tuple{z}=(\vect{z}_1,\ldots,\vect{z}_k)$. By \Cref{lem:shell-cut} each increment
is positive until termination, so the $\vect{z}_i$ are distinct.

For each $(i,\vect{z}')\in\{1,\dots,k\}\times Z'$, form
$F_{\vect{z}_i,a}$ and $F'_{\vect{z}',a}$ for every $a\ge s$ at
which either level is nonempty. If any level has unequal
multiplicities, set $M_{i,\vect{z}'}=\varnothing$. Otherwise compute
$\mathsf{Center}_D(F_{\vect{z}_i,a},F'_{\vect{z}',a})$ once per common level and glue
these cosets together with the map on the line $\vect{z}_i\mapsto \vect{z}'$.
Store the resulting coset $M_{i,\vect{z}'}$. Its specification is
\begin{equation}
 \label{eq:star-mark}
 M_{i,\vect{z}'}=\{u:U_{\vect{z}_i}\xrightarrow{\sim}U'_{\vect{z}'}:
      u\vect{z}_i=\vect{z}',\ uN_{\vect{z}_i}=N'_{\vect{z}'}\},
\end{equation}
where $\sim$ denotes a linear isometry. Such a map preserves each
level since it carries the marked center to its counterpart.

For every ordered tuple $\tuple{z}'=(\vect{z}'_1,\ldots,\vect{z}'_k)$ of distinct
elements of $Z'$, set $U'=\sum_i U'_{\vect{z}'_i}$. Skip unequal sum
ranks or an empty named gluing $G_{\tuple{z}'}=\mathsf{Glue}((M_{i,\vect{z}'_i})_i)$.
Otherwise compute and store
\begin{align}
 T_{\tuple{z}'}&=\mathsf{LIP}\bigl(\pi_{U^\perp}(\Z X),\pi_{(U')^\perp}(\Z X')\bigr),\notag\\
 C_{\tuple{z}'}&=\Phi(G_{\tuple{z}'}\oplus T_{\tuple{z}'};
                       X,X';\tuple{z},\tuple{z}').
 \label{eq:shell-star-branch}
\end{align}
The product group preserves the orthogonal sum of the integer span of
the chosen centers and their neighbors with $\pi_{U^\perp}(\Z X)$.
Return the union of the
$C_{\tuple{z}'}$ in compact form as in the proof below.
\end{enumerate}

\begin{proposition}[Termination and exactness]\label{prop:recursion}
\Cref{alg:lip} and $\mathsf{Shell}_D$ terminate and compute their
respective full transporters.
\end{proposition}
\begin{proof}
Order calls lexicographically by $(D,D+1)$ for a lattice call of rank $D$
and $(D,d)$ for a finite call of dimension $d$. Finite children arise
from sets in $\vect{y}+E^\perp$ or in the proper hyperplane
$\{\vect{x}:\langle \vect{z}_i,\vect{x}\rangle=a\rho^2\}$. Their centered dimensions
are strictly smaller. For each fresh lattice call of rank $r$,
\begin{equation}
 \label{eq:shell-progress}
 r\le
 \begin{cases}
  2d/3 & \text{in Step~\ref{step:shell-bal}},\\
  d/3  & \text{in Step~\ref{step:shell-small}},\\
  d/2  & \text{in Step~\ref{step:shell-star}} .
 \end{cases}
\end{equation}
The chain in a lattice call produces at most $D$ finite calls and
uses the zero-rank isometry at its end. Every recursion edge therefore
decreases the indicated order.

For exactness, induct on this order. \Cref{lem:lift} gives the lattice
step. For the finite step, every $u\in\Iso(X,X')$ sends $\Z X$ to $\Z X'$
and sends the family of eligible neighborhood spans to its counterpart.
In the cut case it sends $W$ to $W'$ and intertwines both projections.
Thus $u$ belongs to the product in \eqref{eq:shell-balanced}.
Conversely the point filter in that equation enforces $uX=X'$.
In the small-side case \eqref{eq:shell-fibers} supplies full fiber
transporters by induction. As $uE=E'$ for every such $u$,
\Cref{cor:assembly-exact} identifies the assembled coset with $\Iso(X,X')$.

In the remaining case, for every tested tuple the invariant is
\begin{equation}
 \label{eq:star-invariant}
 C_{\tuple{z}'}=\{u\in\Iso(X,X'):u \vect{z}_i=\vect{z}'_i\text{ for }1\le i\le k\},
\end{equation}
where a skipped tuple has empty coset. For a map on the right,
correlation preservation gives \eqref{eq:star-mark} on each chosen neighborhood.
The restrictions already agree on their actual sum, and the map
sends $\Z X$ to $\Z X'$, so its complementary restriction is in $T_{\tuple{z}'}$.
The reverse inclusion follows from \eqref{eq:shell-star-branch}.
Every isometry occurs at the tuple of its center images, regardless
of how ties in \eqref{eq:star-greedy} were broken on the source.

If all branches are empty, return $\varnothing$. Otherwise, index the
nonempty branches as $a_iH_i$ and choose one index $j$. Return
\[
  a_j\big\langle H_i,\ a_j^{-1}a_i : i\big\rangle.
\]
By \Cref{lem:assembly-merge} this coset contains every $a_iH_i$ and lies
in $\Iso(X,X')$. Equation~\eqref{eq:star-invariant} makes their union
the full transporter, proving equality.
\end{proof}
\section{Filtering Isometry Cosets}\label{sec:filter}

Fix a reference lattice $\lat{M}$ of rank $d$ and put $V=\Q\lat{M}$.
Let $\mat{G}$ be the rational Gram matrix of the given basis of $\lat{M}$.
We are given generators of $G\le\Aut(\lat{M})$. Write
$\mat{A}_g\in\Aut(\mat{G})$ for the matrix of $g\in G$ in this basis.
For a left action write
\[
 G_{X\to Y}=\{g\in G:gX=Y\},\qquad G_X=G_{X\to X}.
\]
If $u\in G_{X\to Y}$, then $G_{X\to Y}=uG_X$.
Let $b$ denote the bit length of the explicit input
to the operation in question. For $d=0$ the group is trivial, and all
transporters follow by a single equality test. Assume $d\ge1$ below.

\begin{lemma}[Integral and permutation representations]\label{lem:filter-residues}
The action of $G$ on $\lat{M}/3\lat{M}$ is faithful. Its action on
$\lat{M}/2\lat{M}$ is faithful on every odd-order subgroup of $G$.
Every $g\in G$ satisfies
\begin{equation}\label{eq:group-entries}
 |(\mat{A}_g)_{ij}|^2\le (\mat{G}^{-1})_{ii}(\mat{G})_{jj}.
\end{equation}
\end{lemma}
\begin{proof}
The real orthogonal group of $\mat{G}$ is compact and the integral matrices
are discrete, so $G$ is finite. A nontrivial kernel contains an element
$g$ of prime order $\ell$. For reduction modulo $p\in\{2,3\}$ write
$\mat{A}_g=\mat{I}_d+p^e\mat{B}$, where $e\ge1$ and
$\mat{B}\not\equiv\mat{0}\bmod p$. If $\ell\ne p$,
the linear term of $\mat{A}_g^\ell-\mat{I}_d$ has valuation $e$ and every
higher term has valuation at least $2e$. For $\ell=p=3$ the three terms have valuations
$e+1$, at least $2e+1$, and at least $3e$, respectively. Both contradict
$\mat{A}_g^\ell=\mat{I}_d$. These cases suffice since $\ell$ is odd for
the asserted modulo-two restriction. For the standard coordinate vectors
$\vect{e}_j$ and dual functionals $\vect{e}_i^*$, Cauchy--Schwarz gives
\[
 |(\mat{A}_g)_{ij}|=|\vect{e}_i^*(\mat{A}_g\vect{e}_j)|
 \le\|\vect{e}_i^*\|_{\mat{G}^{-1}}\|\mat{A}_g\vect{e}_j\|_{\mat{G}}
 =\sqrt{(\mat{G}^{-1})_{ii}(\mat{G})_{jj}}.
\]
\end{proof}

We perform permutation-group operations on the $3^d$ residue vectors.
We represent subgroups of a quotient by their preimages and lift
straight-line programs by evaluating them in the matrix generators
\cite[Secs.~3--4, 9]{STOC:KanLuk90}. By \eqref{eq:group-entries}, every
intermediate matrix product has entry bit length polynomial in $b$.
We use the following convention for all subgroup computations.
If $H\le G$ has an auxiliary action on $S$, compute its stabilizers
on the disjoint union $(\lat{M}/3\lat{M})\sqcup S$ via the given generators. The
first component retains the entire kernel of the action on $S$. For a
single bounded orbit the second component can be restricted to that
orbit, constructed by traversal. After every stabilizer, kernel, or
inverse-image computation discard each generator already contained
in the subgroup generated by the preceding retained generators. Each
strict enlargement at least doubles the order. Hence every stored
list has length at most $\log|G|\le d^2\log 3$, independently of
the number of successive calls.

\begin{lemma}[Removing the solvable radical]\label{lem:filter-radical}
Let $R$ be the solvable radical of $G$. In deterministic
$2^{O(d)}\operatorname{poly}(b)$ time one can compute $H_0\le G$ and a
left transversal for $G/H_0$ such that
\[
 H_0\cap R=1,\qquad [G:H_0]\le 3^{3d}2^{3d}.
\]
\end{lemma}
\begin{proof}
Compute $R$ by problem P16(i) of \cite{STOC:KanLuk90}, taking the cyclic
groups of prime order $p\le 3^d$ as allowable factors. This finite list suffices
since $G$ embeds in $\operatorname{Sym}(3^d)$. In $W=\lat{M}/3\lat{M}$
define a filtration by
\[
 W_0=\{\vect{0}\},\qquad W_{i+1}/W_i=\operatorname{soc}_{\mathbb{F}_3[R]}(W/W_i).
\]
Here the socle is the sum of all simple submodules. Each nonzero
quotient contains a simple submodule, so $W_s=W$ for some $s\le d$.
Normality of $R$ gives $gW_i=W_i$ for all $g\in G$, by induction. For
each $\vect{v}\in W/W_i$ compute its cyclic submodule
$U=\mathbb{F}_3[R]\vect{v}$ by linear closure under the generators.
It is simple precisely if $U\ne\{\vect{0}\}$ and
$\mathbb{F}_3[R]\vect{w}=U$ for every $\vect{0}\ne\vect{w}\in U$. Enumeration
over at most $3^d$ vectors in either loop therefore computes each socle.

Set $\bar W=\bigoplus_{i<s}W_{i+1}/W_i$ and $N=\ker(R\to\GL(\bar W))$.
In a filtration basis, $N$ embeds in the unitriangular group over
$\mathbb{F}_3$, so $N$ is a $3$-group. The group $R/N$ acts faithfully
and completely reducibly on $\bar W$ by construction. The group $N$ acts
faithfully on $\lat{M}/2\lat{M}$ by \Cref{lem:filter-residues} and completely
reducibly by Maschke's theorem. The base-size bound for solvable
completely reducible linear groups \cite[Thm.~1.1]{fgHM} gives
$\tuple{x}\in\bar W^3$ with $R_{\tuple{x}}=N$ and
$\tuple{y}\in(\lat{M}/2\lat{M})^3$ with $N_{\tuple{y}}=1$.
Zero entries may pad a shorter tuple. Thus $R_{(\tuple{x},\tuple{y})}=1$.

Search the $3^{3d}2^{3d}$ elements
$\tuple{z}\in\bar W^3\times(\lat{M}/2\lat{M})^3$ by stabilizer tests until
$R_{\tuple{z}}=1$. Return $H_0=G_{\tuple{z}}$ and the representatives
from the orbit traversal. Then $H_0\cap R=R_{\tuple{z}}$ and
$[G:H_0]=|G\tuple{z}|\le3^{3d}2^{3d}$.
Each test acts on at most $3^d+3^{3d}2^{3d}$ points, including the
faithful component. Even a separate traversal for every candidate costs
$2^{O(d)}\operatorname{poly}(b)$ in total.
\end{proof}

\begin{lemma}[A faithful permutation action of small degree]\label{lem:small-action}
In deterministic $2^{O(d)}\operatorname{poly}(b)$ time one can compute
$H\le G$, a left transversal of size $[G:H]\le 2^{O(d)}$, and a faithful
action $\sigma:H\hookrightarrow\operatorname{Sym}(\Omega)$ with
$|\Omega|=O(d)$. The same bound suffices to convert elements between the
matrix and permutation representations of $H$.
\end{lemma}
\begin{proof}
Let $H_0,R$ be as in \Cref{lem:filter-radical}. The quotient map identifies
$H_0$ with its image in $\bar G=G/R$. The socle of $\bar G$ is
$S=\prod_{i\in I} S_i$, a direct product of nonabelian simple groups,
since $\bar G$ has trivial solvable radical. Further,
$C_{\bar G}(S)=1$, since a nontrivial normal centralizer would contain a
minimal normal subgroup of $\bar G$, hence a subgroup of
$S\cap C_{\bar G}(S)=Z(S)=1$. Compute the socle by problem P15(i) of
\cite{STOC:KanLuk90}. To recover its simple factors, repeatedly take a
minimal normal subgroup of the remaining direct product and replace
that product by its centralizer of the chosen factor (problems P11(iii)
and P6(i)). The first nontrivial term of a chief series of the remaining
product is one simple factor. Determine the simple types and compute minimum-degree
permutation representations by \cite[Thm.~2.11]{fgLST}. Specifically,
each $S_i$ is supplied as $\widetilde S_i/R$, where
$\widetilde S_i$ is its preimage in the original permutation group of
degree $3^d$. This is the simple-quotient input required by that theorem.
After generator reduction, each of $R$ and $\widetilde S_i$ is given
by $O(d^2)$ permutations on $3^d$ points. There are at most
$\log|G|=O(d^2)$ factors, so these deterministic computations take
$2^{O(d)}\operatorname{poly}(b)$ time in total.

Write $I_A=\{i:S_i\simeq\operatorname{Alt}(t_i),\ t_i\ge7\}$,
$I_B=I\setminus I_A$, and $S_B=\prod_{i\in I_B}S_i$. For $i\in I_A$
let $\alpha_i:S_i\to\operatorname{Sym}(\Omega_i)$ be its representation
on $t_i$ points. To identify $I_A$ without choices of simple-group names,
test whether the computed degree $t_i$ satisfies $t_i\ge7$ and
$|S_i|=t_i!/2$. Indeed, the image then has index two in
$\operatorname{Sym}(t_i)$. Conversely $\operatorname{Alt}(t)$ acts on $t$ points
and has order $t!/2>(t-1)!$ for $t\ge7$. Conjugation by $h\in H_0$ permutes the factors,
$hS_i h^{-1}=S_{hi}$. For each generator $h$ compute $hi$ by comparing
$h\widetilde S_i h^{-1}$ with the listed preimages by mutual generator
membership. There is a unique bijection
$\beta_{h,i}:\Omega_i\to\Omega_{hi}$ such that for every $x\in S_i$,
\[
 \beta_{h,i}\,\alpha_i(x)
       =\alpha_{hi}(hxh^{-1})\,\beta_{h,i}.
\]
Indeed $\alpha_i(S_i)$ is the index-two alternating subgroup,
$\Aut(\operatorname{Alt}(t_i))=\operatorname{Sym}(t_i)$ for
$t_i\ge7$, and the centralizer of this natural action is trivial.
Try all images of one point and propagate these equations under
generators, using transitivity. For a lift $x\in\widetilde S_i$, express
$hxh^{-1}$ as a straight-line program in the generators of $\widetilde S_{hi}$.
Evaluate it on their images under $\alpha_{hi}$, with $R$ acting trivially. Uniqueness gives
$\beta_{gh,i}=\beta_{g,hi}\beta_{h,i}$, hence an action of $H_0$.

To bound its degree, put $m=\lfloor d/2\rfloor$ and write $v_2$ for
the $2$-adic valuation. The order formula for $\GL_d(\mathbb{F}_3)$ gives
\[
 \sum_{i\in I_A}v_2(t_i!/2)
 \le v_2(|\GL_d(\mathbb{F}_3)|)
 =d+2m+v_2(m!)\le 5d/2.
\]
Here $v_2(3^j-1)=1$ for odd $j$ and $2+v_2(j)$ for even $j$.
Since $v_2(t!/2)\ge\lfloor t/2\rfloor-1$,
$\sum_{i\in I_A}t_i=O(d)$.

Let $E$ be the preimage of $S_B$ in $G$. Its composition factors come
from $R$ and the $S_i$ for $i\in I_B$. Thus none is alternating of
degree greater than six. Robinson's bound for the Fitting subgroup
$F(E)$, the largest nilpotent normal subgroup of $E$, gives
$[E:F(E)]\le60^{d-1}$ \cite[Thm.~1.2(i), the bound on~$\alpha$]{fgRobinson}.
Since $F(E)$ is solvable and normal in $E$, and $E/R\simeq S_B$ has no
nontrivial solvable normal subgroup, $F(E)\le R$. Hence
$|S_B|=[E:R]\le60^{d-1}\le240^d$.

For each $i\in I_B$, list the elements of $S_i$ by traversal from the
identity in $\widetilde S_i/R$, identifying two lifts $u,v$ by the
membership test $u^{-1}v\in R$. An ordered pair with lifts $u,v$
generates $S_i$ exactly when $\langle R,u,v\rangle=\widetilde S_i$.
Test the pairs until one succeeds, as guaranteed by \cite{fgGK}. Denote
this pair by $p_i$. On assignments
$p=(p_i)_{i\in I_B}$ let $H_0$ act by
$(h p)_{hi}=h p_i h^{-1}$, componentwise on each pair. Let $H=(H_0)_p$.
The orbit has size at most $\prod_{i\in I_B}|S_i|^2=|S_B|^2$,
so its traversal gives $H$ and a transversal of $H_0/H$. Define
\[
 \Omega=\Bigl(\bigsqcup_{i\in I_A}\Omega_i\Bigr)\sqcup I_B
\]
with $H$ acting by the $\beta_{h,i}$ and by conjugation on factor
indices. An element in the kernel centralizes each $S_i$ for
$i\in I_A$ by faithfulness of $\alpha_i$. For $i\in I_B$ it fixes $i$
and hence fixes its ordered generating pair. It therefore centralizes
$S$, and is the identity in $H_0$. Finally $|I_B|\le\log |S_B|$ and
\[
 |\Omega|=O(d),\qquad [G:H]\le 3^{3d}2^{3d}|S_B|^2=2^{O(d)}.
\]
Multiply the two transversals to obtain one for $G/H$. Constructive
membership supplies straight-line programs for conversions in either
direction, with the matrix sizes bounded by \eqref{eq:group-entries}.
\end{proof}

\begin{lemma}[Transporting ordered tuples]\label{lem:filter-tuples}
Let $a\in G$, $H\le G$, and $\tuple{x},\tuple{y}\in V^r$. The transporter
$\{u\in aH:u\tuple{x}=\tuple{y}\}$ is computable as a compact coset
in deterministic $2^{O(d)}\operatorname{poly}(b)$ time.
\end{lemma}
\begin{proof}
Intersect with the $r$ vector equations in order. For one equation
$u\vect{x}=\vect{y}$, clear a common denominator so
$\vect{x},\vect{y}\in\lat{M}$. Initially $(a_0,H_0)=(a,H)$.
Write $[\vect{v}]_i=\vect{v}\bmod 2^i\lat{M}$. Whenever the current
coset is nonempty, we maintain the invariant
\[
 a_iH_i=\{u\in aH:[u\vect{x}]_i=[\vect{y}]_i\},\qquad
 H_i=H_{[\vect{x}]_i}.
\]
It holds for $i=0$. The set of lifts of $[\vect{x}]_i$ to
$\lat{M}/2^{i+1}\lat{M}$ is an $H_i$-set of size $2^d$.
Both $[\vect{x}]_{i+1}$ and $[a_i^{-1}\vect{y}]_{i+1}$
belong to this set. If they are in different
$H_i$-orbits, the transporter is empty. Otherwise orbit traversal gives
$h_i\in H_i$ carrying the first lift to the second. Set
\[
 a_{i+1}=a_i h_i,\qquad H_{i+1}=(H_i)_{[\vect{x}]_{i+1}}.
\]
The transporter of the two lifts in $H_i$ is $h_i H_{i+1}$,
which proves the invariant at $i+1$.

Choose an integral bound $B$ on $\|\vect{y}\|_\infty$ and on
$\|g\vect{x}\|_\infty$ for all $g\in G$ using \eqref{eq:group-entries}.
Once $2^i>2B$, the coordinate differences have magnitude less than
$2^i$, so congruence implies equality. The bit length of $B$ is
polynomial in $b$. A single lift step uses permutation operations on
$2^{O(d)}$ points. Repeating for all $r$ entries gives the bound.
\end{proof}

\begin{corollary}[Filtering by point records]\label{cor:records}
Let $P,P'$ be explicit finite sets of colored ordered tuples of rational
vectors in source and target spaces, respectively, with colors fixed.
Given a rational isometry $a$ to the target, the set
$\{u\in aG:uP=P'\}$ is computable as a compact coset in deterministic
$2^{O(d)}\operatorname{poly}(b)$ time.
\end{corollary}
\begin{proof}
Choose $H,\sigma,\Omega$ and a transversal $T$ by \Cref{lem:small-action}.
For $g\in T$ put $P_g=(ag)^{-1}P'$.
We compute $H_{P\to P_g}$ on the domain $\Omega$.

Partition the underlying tuples in $P\cup P_g$ by arity and $H$-orbit
using pairwise tests from \Cref{lem:filter-tuples}. Fix a representative
$\tuple{v}_0$ in each class and a numbering $\lambda:\Omega\to[|\Omega|]$.
For each tuple $\tuple{v}$ of the class, form its transporter and the
corresponding labeling coset
\[
 C_{\tuple{v}}=\{h\in H:h\tuple{v}=\tuple{v}_0\},\qquad
 \widehat C_{\tuple{v}}=\lambda\circ\sigma(C_{\tuple{v}}).
\]
Specifically, \Cref{lem:filter-tuples} returns
$C_{\tuple{v}}=h_{\tuple{v}}H_{\tuple{v}}$. Store the labeling
$\lambda\circ\sigma(h_{\tuple{v}})$ and the images under $\sigma$ of the
generators of $H_{\tuple{v}}$.
For a fixed class, distinct tuples give disjoint nonempty cosets. In
the full orbit of $\tuple{v}_0$ the same definition gives
$\widehat C_{\eta\tuple{v}}=\widehat C_{\tuple{v}}\circ\sigma(\eta)^{-1}$
for all $\eta\in H$.
Encode a record set by the family of sets of $\widehat C_{\tuple{v}}$
indexed in a common order by class and color. Add the distinguished labeling coset
$\lambda\circ\sigma(H)$ to this family. Its stabilizer under domain
relabeling is exactly $\sigma(H)$. The disjointness and equivariance
identities therefore give
\[
 \Iso(\operatorname{Enc}(P),\operatorname{Enc}(P_g))
     =\sigma(H_{P\to P_g}),
\]
where $\operatorname{Enc}$ denotes the encoding and both sides act on $\Omega$.

Canonize the two encodings as objects made of finite sets, ordered
tuples and labeling cosets using \cite[Thm.~17 of the
\href{https://arxiv.org/abs/1806.07466v2}{full version}]{STOC:SchWie19}.
The ground set for canonization is $\Omega$. The theorem takes each
labeling coset by a representative and generators. For $s$ input
records, the construction needs at most $s$ orbit cosets and at most
$s^2$ class--color positions, even if a tuple has a larger orbit.
With the full labeling coset as the initial allowed labelings, the
largest ground-set orbit has size at most $|\Omega|$. Its cost is thus
$2^{O(|\Omega|)}$ times a polynomial in the explicit encoding size.
For $\Omega=\varnothing$, faithfulness gives $H=1$ and equality of
the two record sets suffices.
Test equality of the labeled encodings by comparing their ordered
components and sets, using subgroup and coset membership for the labeling
cosets. Different canonical forms give the empty transporter. For identical
forms, take canonical labelings $\ell,\ell'$ from the respective
output cosets. Then $(\ell')^{-1}\ell$ maps the source encoding to
the target, and the source output coset equals
$\ell\circ\sigma(H_P)$. Converting its generators and the representative
back to matrices gives $H_{P\to P_g}=h_g H_P$.

Let $T^+=\{g\in T:H_{P\to P_g}\ne\varnothing\}$. For empty $T^+$
return the empty set. Otherwise put $u_g=ag h_g$ for $g\in T^+$
and choose any such map $u_*$. The disjoint coset union yields
\[
 \{u\in aG:uP=P'\}=\bigsqcup_{g\in T^+}u_g H_P,\qquad
 G_P=\langle H_P,\ u_*^{-1}u_g\ (g\in T^+)\rangle.
\]
Indeed, left multiplication by $u_*^{-1}$ sends this union onto $G_P$.
Return $u_*G_P$. Retaining a generator
only when it enlarges the subgroup leaves at most
$\log|G|\le d^2\log 3$ generators. There are $2^{O(d)}$
transversal elements. For each, the number of explicit tuples, the
number of transport tests, and the size of the encoding are polynomial
in $b$ and the size of the computed group representations. This gives
the claimed bound.
\end{proof}

\begin{theorem}[Filtering by a lattice]\label{thm:filter}
Let $a:V\to V'$ be a supplied rational isometry. For full-rank rational
lattices $\lat{K}\subseteq V$, $\lat{K}'\subseteq V'$ given by bases, the set
\[
 \mathsf{Filter}(aG;\lat{K},\lat{K}')=\{u\in aG:u\lat{K}=\lat{K}'\}
\]
is computable as a compact coset in deterministic $2^{O(d)}\operatorname{poly}(b)$
time. An empty candidate coset gives the empty set.
\end{theorem}
\begin{proof}
Let $\Vor(\lat{K})$ consist of the signed vectors joining $\vect{0}$
to the centers of facet-adjacent cells of the Voronoi tessellation of
$\lat{K}$. For any isometry $u$, $u\Vor(\lat{K})=\Vor(u\lat{K})$.
Further, $\Z\Vor(\lat{K})=\lat{K}$. For each $\vect{x}\in\lat{K}$,
a generic polygonal path from the interior of the cell of $\vect{0}$
to that of $\vect{x}$ crosses one facet at a time, and summing the
center differences gives $\vect{x}$. Hence
\[
 u\lat{K}=\lat{K}'\quad\Longleftrightarrow\quad u\Vor(\lat{K})=\Vor(\lat{K}').
\]

Compute $\Vor(\lat{K})$ and $\Vor(\lat{K}')$ with the deterministic
Voronoi algorithm \cite{mv}, which returns at most $2(2^d-1)$ vectors
per lattice. For its rational Euclidean input, factor the basis Gram
$\mat{G}_{\lat{K}}=\mat{R}^{\transpose}\mat{D}\mat{R}$ over $\Q$
with $\mat{D}$ positive diagonal.
For each $(\mat{D})_{ii}=p/q>0$ in lowest terms, write
\[
 pq=\sum_j d_j4^j,\qquad
 p/q=\sum_j d_j(2^j/q)^2,\qquad d_j\in\{0,1,2,3\}.
\]
Use a separate block of coordinates for each $i$, with $d_j$ copies of
$2^j/q$. The resulting rectangular rational matrix $\mat{C}$ satisfies
$\mat{C}^{\transpose}\mat{C}=\mat{D}$. Thus $\mat{C}\mat{R}$ realizes
the rank-$d$ basis in polynomial encoding length. Clear a common denominator
before the call and invert the known scaled embedding on its image afterward.

For basis vectors $\vect{b}_1,\ldots,\vect{b}_d$ of $\lat{K}$ and covering
radius $\mu$, rounding real basis coefficients gives $2\mu\le\sum_j\|\vect{b}_j\|$.
A point on a common facet is within $\mu$ of both adjacent centers.
Consequently each $\vect{v}=\sum_j c_j\vect{b}_j\in\Vor(\lat{K})$ satisfies
\[
 |c_i|^2\le (\mat{G}_{\lat{K}}^{-1})_{ii}\|\vect{v}\|^2
 \le (\mat{G}_{\lat{K}}^{-1})_{ii}\Bigl(\sum_j\|\vect{b}_j\|\Bigr)^2.
\]
The returned coordinates therefore have polynomial bit length. The same
holds for $\lat{K}'$. Apply \Cref{cor:records} with one color and one vector per
tuple. The total cost is $2^{O(d)}\operatorname{poly}(b)$.
\end{proof}
\section{Invariant Subspaces and Fibers}\label{sec:assembly}

A projection partitions a point set into fibers. Even when the isometries between
every pair of fibers are known, the group acting on their labels may be large.
For example, the signed permutation group on $\Q^w$ has order $2^w w!$,
whereas the orbit of the span of the first $\lfloor w/2\rfloor$ coordinates has
size $\binom{w}{\lfloor w/2\rfloor}$. We first construct a subspace with a
single-exponential orbit for an arbitrary finite rational orthogonal group.
We then use it to combine the fiber isometries.

\subsection{Balanced Rational Subspaces}

Fix a rational Euclidean space $E$ of dimension $w\ge2$. A subspace $S\le E$
is \emph{balanced} if $w/3\le\dim S\le2w/3$, always relative to the original
dimension $w$. For $G\le\Orth(E)$ finite, a state of the construction is
a subgroup $\Gamma\le G$, a finite $\Gamma$-set $\Omega$ of size $m$, and a
$\Gamma$-invariant subspace $T\le E$ of dimension $>2w/3$. Form the paired image
\begin{equation}\label{eq:assembly-state}
 P=\{(g|_\Omega,g|_T):g\in\Gamma\},\qquad
 C=\rho(\ker\sigma),\qquad F=\Q[C],
\end{equation}
where $\sigma,\rho$ are the permutation and matrix projections of $P$.
The invariant is that $F\subseteq\operatorname{End}_{\Q}(T)$ is a field.
Every subgroup constructed in $P$ is lifted by inverse image to $\Gamma$.
In particular, its index and a lifted transversal remain valid in $\Gamma$.
The map $\rho$ restricts to an isomorphism $\ker\sigma\simeq C$ by the
definition of the paired image.

\begin{lemma}[Indices controlled by the permutation action]\label{lem:assembly-conjugation}
In a state satisfying~\eqref{eq:assembly-state}, let $U\le P$, $V\trianglelefteq U$,
and assume $U/V$ abelian. Then
\begin{equation}\label{eq:assembly-abelian-bound}
 |C|\le 2w^2,\qquad |U/V|\le 2w^2\,3^{m/3}.
\end{equation}
Suppose $P'\le P$ normalizes a central simple $K$-algebra $J$ of degree $r$
acting on $T$, and fixes the number field $K$ pointwise under conjugation.
The subgroup of $P'$ fixing $J$ pointwise has index at most
$2^{O(r\log(2r))}\,2w^2\,3^{m/3}$.
\end{lemma}
\begin{proof}
The finite subgroup $C\le F^\times$ is cyclic of order $k$, so
$\varphi(k)\le [F:\Q]\le\dim T$ and $k\le2\varphi(k)^2$.
For $C_U=U\cap\ker\sigma$ the exact sequence
\[
  1\longrightarrow VC_U/V\longrightarrow U/V
  \longrightarrow \sigma(U)/\sigma(V)\longrightarrow1
\]
has kernel of order at most $|C|$. The abelian quotient of the
degree-$m$ permutation group $\sigma(U)$ has order at most
$3^{m/3}$~\cite{KovacsPraeger89}.

Choose an embedding $K\hookrightarrow\mathbb{C}$. Since
$J\otimes_K\mathbb{C}\simeq M_r(\mathbb{C})$, the conjugation image $I$
on $J$ embeds in $\operatorname{PGL}_r(\mathbb{C})$~\cite[Sec.~7.7]{alg-Voight}.
The inverse image of $I$ in $\operatorname{SL}_r(\mathbb{C})$ is finite
with kernel of order $r$. Jordan's theorem gives an abelian subgroup
$I_0\le I$ of index $2^{O(r\log(2r))}$ by taking the image of an abelian
subgroup of this lift~\cite{collins}. The preimage of $I_0$ in $P'$ exhibits
$I_0$ as an abelian section of $P$. Multiplying $[I:I_0]$ by the bound
for $|I_0|$ in~\eqref{eq:assembly-abelian-bound} proves the assertion.
\end{proof}

\begin{lemma}[Counting scalar commutator characters]\label{lem:assembly-characters}
Let $A$ be a simple rational algebra with center $K$, let $N\le A^\times$
generate $A$ as a rational algebra, and let $D\le A^\times$ be finite.
If $gvg^{-1}v^{-1}\in K^\times$ for every $(g,v)\in N\times D$, then
\begin{equation}\label{eq:assembly-character-bound}
 [D:D\cap K^\times]\le\dim_K A,\qquad
 |D|\le (\dim_K A)\,|\mu(K)| ,
\end{equation}
where $\mu(K)$ denotes the roots of unity in $K$.
\end{lemma}
\begin{proof}
Write $gvg^{-1}=\chi_v(g)v$. The scalar commutator assumption gives
$\chi_v(gh)=\chi_v(g)\chi_v(h)$ and $\chi_{vu}(g)=\chi_v(g)\chi_u(g)$.
Thus $v\mapsto\chi_v$ is a homomorphism $D\to\operatorname{Hom}(N,K^\times)$.
Its kernel is $D\cap K^\times$ because $N$ generates $A$.
Choose a representative $v_i$ for each occurring character $\chi_i$.
In a shortest nonzero $K$-linear relation $\sum_i a_i v_i=0$ with
nonzero coefficients, at least two indices occur. Choose $g$ with
$\chi_i(g)\ne\chi_j(g)$ for two such indices. Conjugation fixes $K$, so
\[
  \sum_h a_h\bigl(\chi_h(g)-\chi_i(g)\bigr)v_h=0
\]
has fewer terms and a nonzero coefficient at $j$. This contradiction gives
the first bound. The kernel is a finite subgroup of $K^\times$, proving the second.
\end{proof}

\begin{lemma}[Halving the permutation domain]\label{lem:assembly-halving}
Suppose a state satisfies~\eqref{eq:assembly-state} and $m\ge2$. Write
\[
  L(m,w)=m+\sqrt w\log(2w)+\log^2(2w).
\]
One can either return a subgroup of $\Gamma$ of index
$2^{O(L(m,w)+w)}$ fixing a balanced subspace, or pass at index
$2^{O(L(m,w))}$ to a state satisfying~\eqref{eq:assembly-state}
with at most $\lceil m/2\rceil$ symbols.
\end{lemma}
\begin{proof}
Take an ordered partition $\Omega=\Omega_1\sqcup\Omega_2$ with sizes
$\lfloor m/2\rfloor,\lceil m/2\rceil$. Stabilize $\Omega_1$ setwise
and then centralize $F$ pointwise, obtaining $P_0\le P$. The two
indices are bounded by $\binom{m}{|\Omega_1|}$ and $[F:\Q]$, respectively. Indeed,
$C$ is normal in $\rho(P)$, so the conjugation action normalizes $F$.
Write $N_i=\ker(P_0\to\operatorname{Sym}(\Omega_i))$. The original
$\ker\sigma$ lies in $P_0$ because its matrix image acts in $F^\times$.
Consequently
\begin{equation}\label{eq:assembly-disjoint}
  N_1\cap N_2=\ker\sigma,\qquad
  \rho([N_1,N_2])\subseteq C\subseteq Z(\rho(P_0)).
\end{equation}
Here the commutator inclusion follows from the disjoint supports of
$\sigma(N_1)$ and $\sigma(N_2)$.

Decompose $T$ into its rational $N_1$-isotypic summands. Normality of
$N_1$ makes their collection $P_0$-invariant. If all dimensions are at
most $2w/3$, choose a summand of dimension at least $w/3$, or accumulate
summands of dimension below $w/3$ until their sum reaches $w/3$. The
sum is balanced because the last increment is smaller than $w/3$.
Its stabilizer has index at most $2^w$, the number of subfamilies.
Otherwise the unique summand of dimension $>2w/3$ is invariant.
Restrict $T$ to it and take the new paired image on the same symbols.
The kernels $N_i$ are the images of their predecessors because the
symbol actions have been retained. The scalar field restricts
injectively since its homomorphism on the nonzero summand is unital.

On the resulting homogeneous module set $A=\Q[\rho(N_1)]$ and
$B=\operatorname{End}_A(T)$. These are mutually centralizing simple
algebras with common center $K$. By~\eqref{eq:assembly-disjoint},
$C\subseteq\rho(N_1)$ commutes with $\rho(N_1)$, whence $F\subseteq K$.
There exist a central division $K$-algebra $\Delta$ of degree $s$ and
positive integers $a,t$ such that
\begin{align}
 A&\simeq M_a(\Delta), & B&\simeq M_t(\Delta^{\mathrm{op}}),\notag\\
 \dim_{\Q}T&=[K:\Q]ats^2, & r&=s\min(a,t)\le\sqrt w.
 \label{eq:assembly-degrees}
\end{align}
These identities follow by writing $T$ as $t$ copies of the simple
$A$-module $\Delta^a$~\cite[Sec.~7.7]{alg-Voight}.
Choose $J$ to be the smaller of $A,B$ in rational dimension, taking
$A$ at equality. Since both rational dimensions are $[K:\Q]$ times
the square of their respective matrix degrees, $J$ has degree $r$.
Both algebras are $P_0$-invariant. Centralize $K$ pointwise at
index at most $[K:\Q]$, and then centralize $J$ to obtain $P_1$.
By \Cref{lem:assembly-conjugation,eq:assembly-degrees},
\[
  \log[P_0:P_1]=O\bigl(m+\sqrt w\log(2w)\bigr).
\]

\emph{Case $J=A$.} The new kernel on $\Omega_1$ has matrix image
\[
  \rho(N_1\cap P_1)\subseteq A\cap B=K .
\]
A unital finite-dimensional rational subalgebra of the field $K$ is a
field. Hence the paired image of $P_1$ on $(\Omega_1,T)$ satisfies
the invariant.

\emph{Case $J=B$.} The group $D=\rho(N_2\cap P_1)$ lies in $A^\times$
by double centralization. By~\eqref{eq:assembly-disjoint} its commutators
with $\rho(N_1)$ lie in $K^\times$. Since $[K:\Q]\le w$, the
cyclotomic bound used in \Cref{lem:assembly-conjugation} gives
$|\mu(K)|\le2w^2$. Then \Cref{lem:assembly-characters} gives
\[
  |D|\le (\dim_K A)\,|\mu(K)|\le 2w^4 .
\]
The group $D$ is normal in $\rho(P_1)$. Centralize $D$ pointwise to
obtain $P_2$. If $|D|>1$, a generating tuple has length at most
$\log|D|$ by successive strict enlargements, so its orbit gives
\[
    \log[P_1:P_2]\le (\log|D|)^2=O(\log^2(2w)).
\]
For $D=1$ this index is one. Now $D'=\rho(N_2\cap P_2)$ lies in the
center of $\rho(P_2)$, since $D'\subseteq D$ and $P_2$ centralizes $D$.
The $D'$-isotypic summands are individually invariant under $P_2$.
Return a balanced sum if all dimensions are at most $2w/3$. Otherwise
restrict $T$ to its unique summand of dimension $>2w/3$. Here $D'$
is abelian and its rational image algebra on one isotypic summand
is a field. The paired image on $(\Omega_2,T)$ satisfies the invariant.
This accounts for all indices and gives the required symbol bound.
\end{proof}

\begin{lemma}[Isotypic subspaces in the original coordinates]\label{lem:assembly-isotypes}
Let a subgroup $U\le G$ be supplied by generators in a basis of a
$G$-invariant lattice $\lat{M}$ with Gram matrix $\mat{G}$ of height $B_*$. The
rational isotypic summands of the $U$-module $E$, and any prescribed
sum of them, have defining equations of height $w^{O(1)}(B_*+1)$.
These equations are computable in time polynomial in the generator
encoding and input length.
\end{lemma}
\begin{proof}
Construct a basis of $A_U=\Q[U]$ consisting of word matrices, starting
with the identity and retaining independent products with generators
until the span is stable. For every $g\in U$ the matrix $\mat{A}_g$
in this basis of $\lat{M}$ is integral and satisfies
$|(\mat{A}_g)_{ij}|^2\le (\mat{G}^{-1})_{ii}(\mat{G})_{jj}$
by~\eqref{eq:group-entries}.
The height of every basis element is therefore at most $w^{O(1)}(B_*+1)$.
Compute the center $Z(A_U)$ by linear commutator equations in the
at most $w^2$ basis elements. It is a product of number fields by
semisimplicity. Let $\mat{B}_1,\ldots,\mat{B}_e$ be a rational basis of
the center. For each integer $u$ with $0\le u\le(e-1)\binom e2$, test
\[
  \mat{Z}_u=\sum_{j=1}^e u^{j-1}\mat{B}_j,\qquad
  \deg\operatorname{minpol}_{\Q}(\mat{Z}_u)=e .
\]
Distinct complex embeddings of the center differ on some basis element,
so each pair excludes at most $e-1$ values of $u$. Some $\mat{Z}_u$ separates
all embeddings and generates the center. Its minimal polynomial is squarefree.
If its irreducible factors are $f_1,\ldots,f_s$, the isotypic summands
on $E$ are $\ker f_i(\mat{Z}_u)$, by the central idempotent decomposition.
The sum indexed by $I$ is the kernel of $\prod_{i\in I} f_i(\mat{Z}_u)$.

Linear equations, matrix powers of degree polynomial in $w$, and the
minimal polynomial have heights $w^{O(1)}(B_*+1)$ by minors and
common denominator bounds. Factoring over $\Q$ is deterministic
polynomial time~\cite{alg-LLL}. After clearing denominators, the
integer factor-height bound gives the same type of height for any
monic product of factors. Evaluation at $\mat{Z}_u$ gives the asserted equations.
\end{proof}

\begin{lemma}[A balanced subspace with a small orbit]\label{lem:balanced-subgroup}
Suppose $\dim E=w\ge2$. Let a finite $G\le\Orth(E)$ be given by generators
and a full $G$-invariant lattice $\lat{M}$. One can deterministically
compute a subgroup $H\le G$,
a left transversal of $H$ in $G$, and a rational $H$-invariant subspace $S$ with
\begin{equation}\label{eq:assembly-balanced}
  [G:H]\le 2^{O(w)},\qquad w/3\le\dim S\le 2w/3 .
\end{equation}
The cost is $2^{O(w)}\operatorname{poly}(b)$ bit operations for total input
length $b$. A basis of $S$ in the original lattice coordinates has height
$w^{O(1)}(B_*+1)$ for input Gram height $B_*$.
\end{lemma}
\begin{proof}
By \Cref{lem:small-action} start with a subgroup $\Gamma$ of index
$2^{O(w)}$ acting faithfully on $m_0=O(w)$ symbols. Taking $T=E$ gives
$F=\Q$ in~\eqref{eq:assembly-state}. Apply \Cref{lem:assembly-halving}
until a balanced sum is returned or $m\le1$. In the latter case $P=\ker\sigma$.
Pass to the kernel of $\rho$ at index $|C|\le 2w^2$ and choose any
$\lceil w/3\rceil$ basis vectors of $T$. The subgroup fixes their span pointwise.

If $m_i$ denotes the symbol count after $i$ continuations, then
$m_{i+1}\le\lceil m_i/2\rceil$, so the number of steps is $O(\log(2w))$
and $\sum_i m_i=O(w)$. The additional terminal cost of stabilizing a
subfamily occurs once. Hence the logarithm of the final index is at most
\[
    O\bigl(w+\sqrt w\log^2(2w)+\log^3(2w)\bigr)=O(w).
\]
For a restriction to $T$, use the lattice $\lat{M}_T=\lat{M}\cap T$.
Reduction modulo three on $\lat{M}_T$ is faithful on its
finite matrix image by \Cref{lem:filter-residues}. The disjoint union of
$\lat{M}/3\lat{M}$, $\lat{M}_T/3\lat{M}_T$, and the symbol domain realizes the original group,
the restriction, and the symbol action simultaneously. Kernels and preimages
are thus permutation-group computations on $2^{O(w)}$ points. Evaluate
the resulting straight-line programs on the original integral generators. At each return compress the lifted generators in the faithful action on
$\lat{M}/3\lat{M}$ as in \Cref{sec:filter}. Each other subgroup is the stabilizer of
a specified object in a proved bounded orbit. For an algebra centralizer
the object is its ordered basis under conjugation. To select $J$,
compute $B=\operatorname{End}_A(T)$ by linear equations. Products of
successive lifted transversals give a left transversal for $H$ in $G$.

To bound the coordinates throughout, let $U\le G$ be the preimage of
any group whose isotypes are needed. For a current $U$-invariant $T$
and a rational simple type $\tau$, semisimplicity gives
\begin{equation}\label{eq:assembly-restriction}
     T[\tau]=T\cap E[\tau].
\end{equation}
Indeed the central projector of $\Q[U]$ onto $E[\tau]$ preserves $T$,
and restricts to the projector onto $T[\tau]$. Compute intersections
with sums of the original-coordinate spaces of \Cref{lem:assembly-isotypes}.
Store the equations defining all successive choices, then solve their
combined system in the original coordinates. At each stage retain independent rows selected from the ambient
isotype equations themselves. Each new system contributes at most $w$
such rows, each of height $w^{O(1)}(B_*+1)$, regardless of the current
coordinates on $T$. There are at most $O(w\log(2w))$ stored rows before
the final elimination. Thus
\Cref{lem:coordinates} gives height $w^{O(1)}(B_*+1)$ at every stage,
including for a basis of the terminal fixed space. Restricted algebras
and their conjugates use these bases and original group matrices in
linear systems of dimension polynomial in $w$. Enumerating the bounded
orbits and evaluating their elements now have the claimed bit cost.
\end{proof}

\subsection{Assembling Fiber Isometries}

Let $Y,Y'\subseteq E$ be finite sets of labels, and let
\[
 X=\bigsqcup_{\vect{y}\in Y}F_{\vect{y}},\qquad
 X'=\bigsqcup_{\vect{y}'\in Y'}F'_{\vect{y}'}
\]
be disjoint unions of nonempty finite point sets in rational Euclidean
spaces. For each pair $(\vect{y},\vect{y}')\in Y\times Y'$ let
$C_{\vect{y},\vect{y}'}\subseteq\Iso(F_{\vect{y}},F'_{\vect{y}'})$
be a compact coset on the piece spans, possibly empty. Given a finite
$G\le\Orth(E)$, denote these data by $I$. For $g\in G$ define
$A_g(I)=\varnothing$ if $gY\ne Y'$, and otherwise put
\begin{equation}\label{eq:assembly-admissible}
 \begin{aligned}
 A_g(I)&=\bigl\{u\in\Iso(X,X'):
       u|_{\Q F_{\vect{y}}}\in C_{\vect{y},g\vect{y}}
       \text{ for every }\vect{y}\in Y\bigr\},\\
 A(I)&=\bigcup_{g\in G} A_g(I).
 \end{aligned}
\end{equation}
For a coset $\gamma G$ of label maps with $\gamma:E\to E'$ an
isometry and $Y'\subseteq E'$, replace $Y'$ by $\gamma^{-1}Y'$ and
reindex the target pieces and pair cosets accordingly. The points of
$X'$ retain their coordinates.

\begin{lemma}[Merging compact cosets]\label{lem:assembly-merge}
Let $a_iH_i\subseteq\Iso(X,X')$ be a nonempty finite family of
nonempty cosets on the full point spans. For any chosen index $j$, the
smallest coset containing their union is
\begin{equation}\label{eq:assembly-merge}
  a_j\big\langle H_i,\ a_j^{-1}a_i : i\big\rangle
       \ \subseteq\ \Iso(X,X').
\end{equation}
\end{lemma}
\begin{proof}
All generators preserve $X$. Any coset containing all $a_iH_i$ contains
$a_j$, so is of the form $a_jH$. Containment then forces
$a_j^{-1}a_i\in H$ and $(a_j^{-1}a_i)H_i\subseteq H$, hence $H_i\le H$.
Conversely the displayed group contains these relative maps and each $H_i$.
\end{proof}

\begin{lemma}[Assembly of indexed point sets]\label{lem:assembly}
Suppose $\dim E=w$, the point spaces have dimension at most $d$, and
generators and a full invariant lattice are given for $G$. Set
$M=\max(|X|,|X'|)$ and let $b$ be the input length. One can compute a
compact, possibly empty, coset $D(I)$ satisfying
\begin{equation}\label{eq:assembly-sandwich}
       A(I)\subseteq D(I)\subseteq\Iso(X,X')
\end{equation}
in deterministic $2^{O(d+w)}\operatorname{poly}(M,b)$ bit operations.
The label sets may span proper subspaces of $E$.
\end{lemma}
\begin{proof}
We give the recursion for $D$ and take~\eqref{eq:assembly-sandwich} as
its invariant. In a merge discard empty entries and return $\varnothing$
if none remain. Return $\varnothing$ for unequal point counts and the
unique map on the zero space if both counts vanish. Henceforth
$|X|=|X'|=M>0$. For $w\le1$, enumerate $G$ (of order at most two).
For each $g$ with $gY=Y'$, \Cref{lem:glue} computes $A_g(I)$ by gluing
the cosets $C_{\vect{y},g\vect{y}}$. Merge these outputs by \Cref{lem:assembly-merge}.

For $w\ge2$, \Cref{lem:balanced-subgroup} supplies $H\le G$, a left
transversal $R$ for $G/H$, and an $H$-invariant orthogonal decomposition
$E=E_1\oplus E_2$ with $\dim E_i\le2w/3$. Write $\pi_i=\pi_{E_i}$
and $H_i=\{h|_{E_i}:h\in H\}$. For each $t\in R$ relabel the target by
\[
 Y^t=t^{-1}Y',\qquad
 F^t_{\vect{y}'}=F'_{t\vect{y}'},\qquad
 C^t_{\vect{y},\vect{y}'}=C_{\vect{y},t\vect{y}'}
 \quad(\vect{y}\in Y,\ \vect{y}'\in Y^t).
\]
Make the following recursive calls.
\begin{enumerate}
\item For each $\vect{a}\in\pi_1Y$ and $\vect{a}'\in\pi_1 Y^t$ form
\begin{align*}
 Y_{\vect{a}}&=\{\vect{b}\in E_2:\vect{a}+\vect{b}\in Y\}, &
 X_{\vect{a}}&=\bigsqcup_{\vect{b}\in Y_{\vect{a}}}F_{\vect{a}+\vect{b}},\\
 Y^t_{\vect{a}'}&=\{\vect{b}'\in E_2:\vect{a}'+\vect{b}'\in Y^t\}, &
 X^t_{\vect{a}'}&=\bigsqcup_{\vect{b}'\in Y^t_{\vect{a}'}}F^t_{\vect{a}'+\vect{b}'} .
\end{align*}
Set $D^t_{\vect{a},\vect{a}'}=\varnothing$ for unequal point counts.
Otherwise compute $D^t_{\vect{a},\vect{a}'}$ by recursion on $E_2$ with
group $H_2$, label sets $Y_{\vect{a}},Y^t_{\vect{a}'}$, the displayed
pieces, and pair cosets $C^t_{\vect{a}+\vect{b},\vect{a}'+\vect{b}'}$
for $(\vect{b},\vect{b}')\in Y_{\vect{a}}\times Y^t_{\vect{a}'}$.
\item Compute $D^t$ by recursion on $E_1$ with group $H_1$, label sets
$\pi_1Y,\pi_1Y^t$, pieces $X_{\vect{a}},X^t_{\vect{a}'}$, and pair cosets
$D^t_{\vect{a},\vect{a}'}$. Return the merge of $(D^t)_{t\in R}$.
\end{enumerate}
Both recursive ranks are strictly smaller than $w$. For the induction,
take $u\in A_g(I)$, write $g=th$ with $h\in H$, and set $h_i=h|_{E_i}$.
For each $\vect{a}\in\pi_1Y$, the equation $hY=Y^t$ and admissibility give
\[
  h_2Y_{\vect{a}}=Y^t_{h_1\vect{a}},\qquad
  u|_{\Q F_{\vect{a}+\vect{b}}}
       \in C^t_{\vect{a}+\vect{b},h_1\vect{a}+h_2\vect{b}}
       \quad(\vect{b}\in Y_{\vect{a}}).
\]
Thus $u|_{\Q X_{\vect{a}}}$ is admissible for the first call with
witness $h_2$ and lies in $D^t_{\vect{a},h_1\vect{a}}$. The second call admits $u$
with witness $h_1$, so $u\in D^t\subseteq D(I)$. In the other direction,
all $D^t$ lie in $\Iso(X,X')$ by induction and the merge
preserves this inclusion. The local calls can use different witnesses
on $E_2$, which explains the first inclusion in~\eqref{eq:assembly-sandwich}.

Let $N(w,M)$ be the maximum number of invocations in the recursion
subtree, including its root, for $M\ge1$ points on either side and
label dimension at most $w$. Fix an internal node of actual dimension
$w$ and put $q=[G:H]$. For each $t$ and $s\ge1$, let $l_{t,s},r_{t,s}$
count the first-step source and target pieces of cardinality $s$.
For fixed $t$, their sizes each sum to $M$, giving
\begin{equation}\label{eq:assembly-pairs}
 \sum_s l_{t,s}r_{t,s}s^2
 \le\Bigl(\sum_s l_{t,s}s\Bigr)\Bigl(\sum_s r_{t,s}s\Bigr)=M^2.
\end{equation}
Unequal-size pairs are tested at this node. With $v=\lfloor2w/3\rfloor$,
the total number of calls at and below the node is at most
\begin{equation}\label{eq:assembly-tree}
 1+\sum_{t\in R}\left(N(v,M)+
                  \sum_{s\ge1}l_{t,s}r_{t,s}N(v,s)\right).
\end{equation}
The $N(v,M)$ term counts the second call even if all first calls
returned empty. Take $a\ge0$ with $q\le2^{aw}$ uniformly, and choose
$c=3(a+2)$. We claim $N(w,M)\le 2^{cw}M^2$. It holds at $w=0,1$.
Using the claim for smaller ranks, \eqref{eq:assembly-pairs} bounds
\eqref{eq:assembly-tree} by $1+2q\,2^{cv}M^2\le2^{cw}M^2$ for
$w\ge2$. The same bound for all smaller actual dimensions follows by
induction. This counts calls on failed instances and includes all $q$
transversal choices at each level.

For the bit cost, use the intersections of the current reference lattice
with $E_1$ and $E_2$ as invariant lattices for the child groups.
Write $B_j$ for the maximum entry height in the label-space data at node
$j$, including the lattice-coordinate metric. By
\Cref{lem:balanced-subgroup,lem:coordinates}, projection, relabeling by
$t^{-1}$, and lattice intersection give
\[
   B_{j+1}+1\le(2w_j)^{O(1)}(B_j+1).
\]
Here each child basis is obtained from systems of order polynomial
in $w_j$. Apply projection and the relabeling separately to each
individual label in that basis. Thus the multiplier in the display
is independent of the number of labels. Since $w_{j+1}\le 2w_j/3$,
its product along a path is $2^{O(\log^2(2w))}$.
For the point-space data choose a basis of each piece span from its
original points. Encode a returned map by the indices of the images of
these basis points in the target. There are at most $d$ indices, and
conversion to a matrix uses a minor of original point coordinates.
Every returned source group acts faithfully on its point set and
preserves the lattice it generates. By \Cref{lem:filter-residues}
its order is at most $3^{d^2}$. Discard redundant generators by membership
tests in the point action, leaving $O(d^2)$ per coset. Thus each table
contains at most $M^2$ cosets of uniformly bounded encoding length,
including the table passed to the second call. The outer fiber
transporters supplied to this recursion are computed once.
All local work, including the gluing at leaves, costs
$2^{O(d+w)}\operatorname{poly}(M,b)$ per node, with a fixed polynomial
independent of depth. Multiplication by the node bound proves the claim.
\end{proof}

\begin{corollary}[Exact assembly on an intrinsic projection]\label{cor:assembly-exact}
Let $V=\Q X$, $V'=\Q X'$, and let rational subspaces
$E\le V$, $E'\le V'$ satisfy $uE=E'$ for every $u\in\Iso(X,X')$.
Take $Y=\pi_E X$, $Y'=\pi_{E'} X'$ and
$C_{\vect{y},\vect{y}'}=\Iso(F_{\vect{y}},F'_{\vect{y}'})$ for all
pairs of projection fibers. If the label transporter
$\Iso(Y,Y')$ is empty then $\Iso(X,X')$ is empty.
Otherwise using the entire label transporter in \Cref{lem:assembly}
gives $D(I)=\Iso(X,X')$.
\end{corollary}
\begin{proof}
Since $X,X'$ span, $Y,Y'$ span $E,E'$. Choose a representative
$\gamma\in\Iso(Y,Y')$ when this coset is nonempty. Its source
group preserves the full lattice $\Z Y$ in $E$, as required by
\Cref{lem:assembly}. Under the relabeling $\vect{y}'\mapsto\gamma^{-1}\vect{y}'$,
the allowed label maps become $\Aut(Y)$. For each $u\in\Iso(X,X')$
the equality $uE=E'$ implies $u(E^\perp)=(E')^\perp$, hence
$\pi_{E'}u=(u|_E)\pi_E$. In particular the induced label map $g=u|_E$ belongs to
$\Iso(Y,Y')$. Applying the projection identity to $u$ and
$u^{-1}$ gives $uF_{\vect{y}}=F'_{g\vect{y}}$ for each $\vect{y}\in Y$.
With the full fiber cosets the same $g$ is a witness for all pieces (equivalently,
$\gamma^{-1}g$ after relabeling). Hence
\[
 \Iso(X,X')\subseteq A(I)\subseteq D(I)\subseteq\Iso(X,X').
\]
This proves equality at the intrinsic projection call even if smaller
recursive calls admitted different local witnesses.
\end{proof}

\begin{example}[Independent projected witnesses]\label{ex:assembly-correlation}
Take $E=\Q^2$, $G=\{\mat{I}_2,-\mat{I}_2\}$, $Y=\{(1,1)\}$ and $Y'=\{(1,-1)\}$.
Give each label the same singleton point set and its unique fiber map.
Then $A(I)=\varnothing$, since $gY\ne Y'$ for both $g\in G$.
The coordinate-axis split with $H=G$ is a valid balanced split. Its
second-coordinate call admits $-1$ and its first-coordinate call admits
$+1$, so this split returns the singleton point isometry. The separate
witnesses would give $\operatorname{diag}(1,-1)\notin G$. This is an
instance of \Cref{lem:assembly} with arbitrary labels. In the application
of \Cref{cor:assembly-exact}, the identity $\pi_{E'}u=(u|_E)\pi_E$
supplies the common witness.
\end{example}
\section{Bit Complexity}\label{sec:complexity}

\begin{lemma}[Cost between lattice calls]\label{lem:shell-budget}
In the recursion tree, distribute unit mass at the root so that the
sum of the children's masses is at most the parent's at each node.
This can be done with logarithmic mass loss $O(D)$ on each path from
a rank-$D$ lattice call up to and including the edge to the next
lattice call, or up to a leaf if it is reached first.
\end{lemma}
\begin{proof}
A block starts with a rank-$D$ lattice call. It ends at the next
lattice edge or at a leaf. Give the root mass $1$. For every
actual recursion edge $(v,w)$ put $\mu(w)=p(v,w)\mu(v)$, using the
following fractions. At a finite node $A$ is the common point count
after the equality check.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Child $w$ of $v$ & $p(v,w)$\\
\midrule
One shell in a rank-$D$ projection chain & $1/D$\\
Either lattice at a two-sided cut & $1/2$\\
Label lattice at a small-side cut & $1/2$\\
Pair of fibers of common size $a$ & $a^2/(2A^2)$\\
Cached level comparison in a neighborhood & $1/(2kA^2)$\\
Projected lattice for a tuple of center images & $1/(2A^k)$\\
\bottomrule
\end{tabular}
\end{center}
Each pair of fibers of a given size is charged once. Writing
$c_a,c'_a$ for the two fiber multiplicities, we have
\[
 \sum_a c_a c'_a a^2\le
 \Bigl(\sum_a c_a a\Bigr)\Bigl(\sum_a c'_a a\Bigr)=A^2 .
\]
There are at most $kA^2$ cached level comparisons and at most $A^k$
ordered target tuples. Hence
\begin{equation}
 \label{eq:shell-mass}
 \sum_{w\text{ child of }v}\mu(w)\le\mu(v)
\end{equation}
at successful and unsuccessful nodes alike. A rejection with no
recursive calls has an empty sum. Tests and failed tuple trials
performed locally are charged to the node in \Cref{thm:cost}.

Charge each edge $-\log p(v,w)$. A block with no shell edge has zero
charge. Otherwise the initial shell edge costs $\log D$. Write
$A_0,\ldots,A_\ell$ for the source set sizes along the finite part of
the path, and let $I$ consist of the indices of its fiber edges.
Each of these finite children is a translate of a nonempty subset of its
parent, so $A_j/A_{j+1}\ge1$.
Since centered dimension strictly decreases, $|I|\le D$. The fiber charge is
\[
 |I|+2\log\prod_{j\in I}\frac{A_j}{A_{j+1}}
 \le D+2\log\prod_{j=0}^{\ell-1}\frac{A_j}{A_{j+1}}
 =D+2\log(A_0/A_\ell)\le D+2\log A_0,
\]
where $A_0\le3^D$.
For the greedy construction, put $m=|Z|$ and
$R=\sum_{\vect{z}\in Z}\dim U_{\vect{z}}$.
The packing bound in \Cref{lem:shell-quantile} holds for every $D$ and gives
$R/m\ge\log_3 B=h/(4\log 3)$. From \Cref{lem:shell-cut},
\begin{equation}
 \label{eq:shell-number-stars}
 k\le\lceil dm/R\rceil,\qquad k\log A=O(d),
\end{equation}
where $h\le\log A\le d\log3$. Thus the one possible lattice restart
edge costs $O(D)$ even when all tuples of center images survive.
A cached level edge receives fraction $1/(2kA^2)$. Since the $k$ centers
are distinct and $\log A<2h$, its charge satisfies
\[
   -\log p(v,w)=1+\log k+2\log A\le 1+3\log A<1+6h.
\]

Assume first that $D\ge D_{\min}$ from \Cref{lem:shell-quantile}. For each
large-shell window $h\ge g(D)$ define
\[
    M_h=c^{-1}\sqrt{D\log(2+D/h)/h}.
\]
Set sizes never increase, so the nonterminal finite nodes in window $h$
form one interval. At each such node take the source potential
$P=1/s_h(X)\le M_h$ from \eqref{eq:shell-code}. On an exact-level edge
inside the interval, $P$ increases by at least one by
\eqref{eq:level-potential}. On a fiber edge in the interval, $P$
cannot decrease by \Cref{lem:shell-quantile}.
If $j$ exact-level edges stay in the interval, telescoping gives
$P_{\mathrm{last}}\ge P_{\mathrm{first}}+j$, hence $j\le M_h$.
At most one further level edge leaves this interval. Charge it to its
parent even if its child rejects before computing a threshold. Each smaller
window starts with its own potential. For the set $\mathcal E_h$ of level
edges whose parent is in window $h$, this gives
\begin{equation}\label{eq:window-charge}
 \sum_{(v,w)\in\mathcal E_h} -\log p(v,w)
 \;\le\; (1+M_h)(1+6h)
 \;=\; O\!\left(h+\sqrt{Dh\log(2+D/h)}\right).
\end{equation}
To sum \eqref{eq:window-charge}, use $h\le D\log 3$. Thus
$u=D/h\ge1/\log 3$, and $\log(2+u)=O(\sqrt{u})$ on this range.
Both terms in the last bound are $O(D^{3/4}h^{1/4})$. If $h_0$ is the
largest window on the path, all others belong to
$\{2^{-j}h_0:j\ge0\}$. Their total charge, including $h_0$, is at most
\[
 O\!\left(D^{3/4}h_0^{1/4}\sum_{j\ge0}2^{-j/4}\right)=O(D).
\]
If the path visits no large-shell window then it has no such edges.
For the finitely many smaller $D$, use $A\le3^D$, $k\le D$ and
path length at most $D+2$ per block. Enlarging the absolute
constant gives the same assertion for all positive $D$.
\end{proof}

\begin{lemma}[Heights between lattice calls]\label{lem:shell-heights}
Suppose the rank-$D$ input Grams of a lattice call have entry height
at most $H$. Every lattice restart within this block has Gram height
at most $2^{O(D)}(H+1)$. All its finite comparisons receive data of
total bit length at most $2^{O(D)}(H+1)$, allowing compact generator
lists at every return.
\end{lemma}
\begin{proof}
Rank zero has no children. For $D>0$, fix one side of \eqref{eq:chain}
and suppress the side index. Write $\lat{L}=\mat{B}\Z^D$ with
$\mat{B}=[\vect{b}_1\ \cdots\ \vect{b}_D]\in\GL_D(\R)$ and
Gram matrix $\mat{G}=\mat{B}^{\transpose}\mat{B}$. The
Euclidean realization $\mat{B}$ is needed only for the proof. Put
$\beta=\max(1,\max_j\|\vect{b}_j\|)$ and
$\sigma=\sqrt{\lambda_{\min}(\mat{G})}$. Let $W_i$ be the sum of the
first $i$ removed shell spans in the original Euclidean space, and
write $\delta_i=\operatorname{covol}(\lat{L}\cap W_i)$, with $\delta_0=1$.
The residual lattice is $\lat{K}_i=\pi_{W_i^\perp}\lat{L}$.
If it has positive rank, some projected input column is nonzero,
so $\lambda_1(\lat{K}_i)\le\beta$.
Write $V_i$ for its shortest span, $k_i=\dim V_i$, and
$W_{i+1}=W_i\oplus V_i$. Restricting the projection to $\lat{L}\cap W_{i+1}$
gives image $\lat{K}_i\cap V_i$ and kernel $\lat{L}\cap W_i$. Taking the
covolumes of a kernel basis and lifted image basis gives
\begin{equation}
 \label{eq:shell-covol}
 \delta_{i+1}=\delta_i\operatorname{covol}(\lat{K}_i\cap V_i)
 \le\delta_i\beta^{k_i}\le\beta^{\dim W_{i+1}} .
\end{equation}
The first inequality uses $k_i$ independent shortest vectors
whose integer span lies in the section.

For $r=\dim W_i$, let $\vect{p}_i$ be the exterior product of a basis of
$\mat{B}^{-1}(\lat{L}\cap W_i)$. Since this coordinate lattice is saturated,
$\vect{p}_i$ is a primitive integral Pl\"ucker vector.
Since $\|(\bigwedge^r\mat{B})\vect{p}_i\|=\delta_i$
and the least singular value of $\bigwedge^r\mat{B}$ is at least $\sigma^r$,
\begin{equation}
 \label{eq:shell-minors}
 \|\vect{p}_i\|_\infty\le\delta_i\sigma^{-r}\le(\beta/\sigma)^r,
 \qquad
 \sigma^2\ge\frac{\det\mat{G}}{(\operatorname{tr}\mat{G})^{D-1}} .
\end{equation}
By clearing the input denominators and taking a determinant, both
$\log\beta$ and $\log(2+1/\sigma)$ are $D^{O(1)}(H+1)$.
Ratios of the primitive minors give echelon coordinates for $W_i$
in the input basis.
The algorithm obtains the same echelon coordinates
by ordinary elimination on the accumulated new directions, taking the
echelon basis at each step. Recompute projections of the original
input columns from this basis and compute a lattice basis for their
integer span by \Cref{lem:coordinates}. This basis of $\lat{K}_i$ in
input coordinates and its Gram matrix $\mat{G}_i$ have height
$D^{O(1)}(H+1)$ independently of $i$.
For a residual shortest vector with integral coordinate column $\vect{x}$,
Cauchy--Schwarz in the $\mat{G}_i$ metric gives
\[
 |x_j|^2\le (\mat{G}_i^{-1})_{jj}\,\vect{x}^{\transpose}\mat{G}_i\vect{x}
          \le (\mat{G}_i^{-1})_{jj}\beta^2 .
\]
This controls the coordinates of the shell in both the residual basis
and the input basis.

Store each finite descendant as indices of a subset $F$ of
$X_i=\Min(\lat{K}_i)$ in the fixed basis of $\lat{K}_i$.
When coordinates in a direction space are needed, select an independent
set of differences of these points and compute the change of basis
from those fixed coordinates.
For nested affine subspaces $T\subseteq P$,
$\pi_T\pi_P(\vect{0})=\pi_T(\vect{0})$. Thus the total center shift is recovered
directly from the original coordinates. Explicitly, for nonempty $F_1\subseteq F$,
the center of $F_1-\vect{o}_F$ equals $\vect{o}_{F_1}-\vect{o}_F$ by
translation and the nested projection identity. This also bounds the
offsets used on return. Choose an affine basis of $F$ with initial point
$\vect{x}_0$ and difference matrix $\mat{S}$. In the metric $\mat{G}_i$
the center is obtained from
\begin{equation}
 \label{eq:shell-center-height}
 \vect{o}_F=\vect{x}_0+\mat{S}\vect{c},\qquad
 (\mat{S}^{\transpose}\mat{G}_i\mat{S})\vect{c}
 =-\mat{S}^{\transpose}\mat{G}_i\vect{x}_0 .
\end{equation}
The coefficient matrix is invertible on this difference basis. Its
minors give height $D^{O(1)}(H+1)$ for each centered coordinate.
In particular we may discard the cut basis after selecting a fiber.
At a lattice restart, a cut basis has height
$(DA)^{O(1)}(H+1)$ by \Cref{lem:shell-cut}, and the sum $U$ of
the chosen neighborhood spans has a basis selected among the current
points. Forming integer spans, taking sections and projections, and
computing the new Gram matrix requires a bounded number of operations from \Cref{lem:coordinates}
on $(DA)^{O(1)}$ entries. Each contributes a multiplicative
$(DA)^{O(1)}$ to the height plus one.

For finite coset maps, the images of a chosen point basis
are actual target points, so the height of every such matrix is bounded
by minors, including after gluing. For Gram matrices $\mat{G},\mat{G}'$,
each $\mat{U}\in\Iso(\mat{G},\mat{G}')$ satisfies
$|(\mat{U})_{ij}|^2\le ((\mat{G}')^{-1})_{ii}(\mat{G})_{jj}$.
For each returned group keep only generators that strictly enlarge the
subgroup generated so far. The faithful action on its reference lattice
modulo three in \Cref{lem:filter-residues} permits membership tests, and its
order is at most $|\GL_D(\mathbb{F}_3)|<3^{D^2}$ for positive $D$.
Thus $O(D^2)$ generators suffice. The marks, pair records in a gluing,
and array of fiber cosets use $(AD)^{O(1)}$ vectors and matrices.
A lattice filter uses at most $2(2^r-1)$ Voronoi vectors per
rank-$r$ lattice. In a basis $\vect{b}_1,\ldots,\vect{b}_r$, a relevant vector is
shortest in its class modulo twice the lattice, which contains a vector
$\sum_j\epsilon_j\vect{b}_j$ with $\epsilon_j\in\{0,1\}$. Its norm is therefore
at most $\sum_j\|\vect{b}_j\|$. For the basis Gram matrix $\mat{G}$, the
dual-coordinate bound used for $\mat{G}_i$ gives entry height
$(1+r)^{O(1)}(1+\operatorname{ht}(\mat{G}))$.
At the union in \eqref{eq:star-invariant}, process the at most $A^k=2^{O(D)}$ branch
cosets successively, inserting their relative maps and generators into the
current group. Since $A\le3^D$, these bounds give both claims.
\end{proof}

\begin{theorem}[Bit complexity]\label{thm:cost}
For rank $n$ and input length $b$, the deterministic bit cost of
Algorithm~\ref{alg:lip} is $2^{O(n)}\operatorname{poly}(b)$.
\end{theorem}
\begin{proof}
On any recursion path let $D_0=n,D_1,\ldots$ be the positive lattice
ranks. Equation~\eqref{eq:shell-progress} gives
$D_{i+1}\le2D_i/3$ and $\sum_iD_i\le3n$. For $n=0$ the output is
the unique isometry. Otherwise \Cref{lem:shell-budget} and
\eqref{eq:shell-mass} imply
\[
 \mu(v)\ge 2^{-C\sum_i D_i(v)}\ge2^{-3Cn}
 \quad\text{for every leaf }v,
 \qquad \sum_{v\text{ leaf}}\mu(v)\le1 .
\]
Here $D_i(v)$ are the positive block ranks on the path to $v$, and $C$
is the uniform block constant of \Cref{lem:shell-budget}. Thus there are
at most $2^{3Cn}$ leaves. Each block contributes at
most $D_i+2$ edges to a path by strict affine dimension decrease.
The depth is $O(n)$ and the number of nodes is $2^{O(n)}$, also when
the final output is empty.

Write $H_i$ for the input height at the $i$th lattice block and
$b_{\mathrm{loc}}$ for the explicit length of the data in a finite call.
By \Cref{lem:shell-heights},
\[
 H_{i+1}+1\le 2^{O(D_i)}(H_i+1),\qquad
 b_{\mathrm{loc}}\le 2^{O(\sum_iD_i)}(b+1).
\]
The graph base case costs
$\exp((\log(2A))^{O(1)})\operatorname{poly}(b_{\mathrm{loc}})$.
For $h<g(D)$, $\log(2A)=O(1+\log^3(2D))$ and every fixed power
of $1+\log(2D)$ is $O(D)$. The positivity conclusion of
\Cref{lem:shell-quantile} covers every other nontrivial finite call.

The rank-$D$ lattice chain uses at most $2D$ individual deterministic shortest-shell
enumerations (one per side at each iteration)~\cite{mv} and $D$ lattice filters. In a finite call
\eqref{eq:shell-number-stars} gives at most $A^k=2^{O(D)}$ tuple
trials, including discarded ones. The subspace computation is
polynomial in its explicit data. The other local operations are
point filters, gluing and assembly, with per-use bound
$2^{O(D)}\operatorname{poly}(b_{\mathrm{loc}})$ by
\Cref{thm:filter,cor:records,lem:glue,lem:assembly}. Their number
per node is $2^{O(D)}$. The fiber cosets in \eqref{eq:shell-fibers}
are evaluated once by outer recursive calls. The assembly subtree
\eqref{eq:assembly-tree} works only with these returned cosets and
never calls the shell or lattice procedure. Its entire cost therefore
enters once per assembly invocation. Explicitly, there are absolute
constants $c_1,c_2,c_3$ for which the outer tree has at most $2^{c_1n}$
nodes, every node has input length at most $2^{c_2n}(b+1)$, and its
local work is at most $2^{c_2n}(2^{c_2n}(b+1))^{c_3}$, after increasing
$c_2$ as needed. Summing this bound gives
$2^{(c_1+(c_3+1)c_2)n}(b+1)^{c_3}$. With \Cref{prop:recursion} this
proves \Cref{thm:lip}.
\end{proof}
\section{Decision, Search and Enumeration}\label{sec:conclusion}
\begin{corollary}\label{cor:list}
Given positive definite rational Gram matrices $\mat{G},\mat{G}'$
of rank $n$ and total bit length $b$, decision and search LIP have
deterministic bit complexity $2^{O(n)}\operatorname{poly}(b)$.
All isometries can be enumerated deterministically in total time
\[
 \bigl(2^{O(n)}+|\Iso(\mat{G},\mat{G}')|\bigr)\operatorname{poly}(b).
\]
\end{corollary}
\begin{proof}
Run \Cref{alg:lip}. By \Cref{thm:lip}, the answer is negative exactly
when the algorithm returns $\varnothing$. In that case the list is empty.
Otherwise the output consists of a representative $\mat{U}$, which solves
search LIP, and a generating set $S$. For enumeration perform a breadth-first
traversal from $\mat{I}_n$ in the Cayley graph of
$H=\langle S\rangle=\Aut(\mat{G})$ with steps
$\mat{A}\mapsto\mat{A}\mat{R}$ for $\mat{R}\in S\cup S^{-1}$, recording each
first visit in a balanced search tree ordered by the entries of $\mat{A}$.
Output $\mat{U}\mat{A}$ at each first visit. Each element occurs exactly
once by connectedness and \eqref{eq:transport}.

For $\mat{A}\in H$, Cauchy--Schwarz in the source and target metrics gives
\[
 |(\mat{A})_{ij}|^2\le(\mat{G}^{-1})_{ii}(\mat{G})_{jj},\qquad
 |(\mat{U}\mat{A})_{ij}|^2\le((\mat{G}')^{-1})_{ii}(\mat{G})_{jj}.
\]
Thus the group elements and output matrices have polynomial entry height
in $b$. The faithful action modulo three from
\Cref{lem:filter-residues} gives $\log|H|\le n^2\log 3$. As in
\Cref{lem:shell-heights}, the preprocessing retains $O(n^2)$ generators.
Each vertex therefore costs $\operatorname{poly}(b)$ bit operations,
including dictionary lookups and matrix output.
\end{proof}

    \section*{AI Usage Disclosure}
The main techniques of this paper were discovered using ChatGPT 6.2 Astra, while the authors formulated the research questions, proposed several  directions in this discovery process, and several optimizations. Moreover, Claude Opus 5.5 was used for the Lean formalization. The authors have verified the results and take full responsibility for the correctness of all content.
    \section*{Acknowledgments}
Kaijie Jiang is supported by the National Cyber Security-National Science and Technology Major Project (2026ZD1500900).
Erkan Tairi is supported by the Austrian Science Fund (FWF) Project J4879-N, by Bakar Funds and Peder Sather Funds.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}

%% file: recursion.tex
  \tikzset{
    recursion/.style={x=1.15cm, y=1cm},
    stage/.style={mapplain, minimum width=3.92cm, minimum height=.73cm},
    two lines/.style={stage, minimum height=.96cm}}
\begin{tikzpicture}[diagram,recursion,
  point call/.style={mapflow, draw=figgreenline, dotted, line width=1pt},
  lattice call/.style={mapflow, draw=figorangeline, dashed, line width=.85pt},
  note/.style={font=\footnotesize, inner sep=2pt}]
  \node[mapbox,minimum width=4.2cm] (project) at (0,0)
    {Projection sequence\\ $\lat{K}_{i,j}\mapsto\pi_{V_{i,j}^\perp}\lat{K}_{i,j}$};
  \node[mapbox,minimum width=3cm] (shell) at (0,-1.63)
    {$\mathsf{Shell}_D(X,X')$};
  \draw[mapflow] ([xshift=-3mm]project.south) --
    node[note,left] {$X_{i,0},X_{i,1}$} ([xshift=-3mm]shell.north);
  \draw[mapflow] ([xshift=3mm]shell.north) --
    node[note,right] {$C_i$} ([xshift=3mm]project.south);

  \node[stage] (compare) at (-2.62,-3.22) {Compare neighborhoods};
  \node[stage] (split) at (2.62,-3.22) {Split along $W$};
  \node[two lines] (glue) at (-2.62,-4.73)
    {Glue level maps, then\\neighborhood maps};
  \node[two lines] (assemble) at (2.62,-4.73)
    {Assemble fibers\\{\footnotesize recurse on $E_2$, then $E_1$}};
  \coordinate (fork) at (0,-2.44);
  \draw[black!80,line width=.7pt] (shell.south) -- (fork);
  \draw[mapflow] (fork) -- node[note,above] {no cut} (compare |- fork) -- (compare);
  \draw[mapflow] (fork) -- node[note,above] {invariant cut} (split |- fork) -- (split);
  \draw[mapflow] (compare) -- (glue);
  \draw[mapflow] (split) -- node[note,right=2pt] {small side} (assemble);

  \draw[point call] ([xshift=-14mm]compare.north) |-
    node[pos=.75,note,above,text=figgreenline] {centered levels} (shell.west);
  \draw[point call] ([xshift=14mm]split.north) |-
    node[pos=.75,note,above,text=figgreenline] {centered fibers\\(small side)} (shell.east);
  \draw[lattice call] (glue.west) -- (-5.85,-4.73) |-
    node[pos=.75,note,above,text=figorangetext] {lattice on $U^\perp$} (project.west);
  \draw[lattice call] (split.east) -- (5.85,-3.22) |-
    node[pos=.75,note,above,text=figorangetext] {two calls (balanced)\\one call (small side)} (project.east);

  \draw[point call] (-4.65,-5.70) -- (-3.82,-5.70)
    node[note,right=3pt,text=black] {fixed $D$, smaller $d$};
  \draw[lattice call] (.60,-5.70) -- (1.43,-5.70)
    node[note,right=3pt,text=black] {new rank $r\le 2d/3$};

  \draw[rounded corners=5pt,draw=black!50,dashed,fill=black!3,line width=.6pt]
    (-5.85,-6.14) rectangle (5.85,-8.25);
  \node[anchor=west] at (-5.62,-6.63) {Backward pass};
  \node[note,anchor=east] at (5.62,-6.63) {$i=t-1,\ldots,0$};
  \node[note] (stored) at (0,-6.63) {$C_i=\Iso(X_{i,0},X_{i,1})$};
  \node[mapbox] (filter) at (0,-7.59)
    {$T_i\gets\mathsf{Filter}(C_i\oplus T_{i+1};\lat{K}_{i,0},\lat{K}_{i,1})$};
  \node (initial) at (-4.42,-7.59) {$T_t=\{\mathrm{id}_0\}$};
  \node (result) at (4.39,-7.59) {$T_0=\Iso(\mat{G}_0,\mat{G}_1)$};
  \draw[mapflow] (stored) -- (filter);
  \draw[mapflow] (initial) -- (filter);
  \draw[mapflow] (filter) -- (result);
\end{tikzpicture}

%% file: rows.tex
\begin{tikzpicture}[diagram,
  scale=.57,
  shortest/.style={rectangle, rotate=45, fill=figgreenline, draw=white,
    line width=.45pt, minimum size=5.1pt, inner sep=0pt}]
  \foreach \offset/\shear/\name in {0/1/\lat{K},11.8/0/\lat{K}'}{
    \begin{scope}[shift={(\offset,0)}]
      \foreach \x in {-4,...,4}
        \draw[figgrid,line width=.35pt] (\x,-3) -- (\x,3);
      \draw[figgrid,line width=.45pt] (-4.5,-3) -- (4.5,-3);
      \fill[figblue!10] (-4.5,2.66) rectangle (4.5,3.34);
      \draw[figblue!45,line width=.45pt] (-4.5,3) -- (4.5,3);
      \draw[axis line] (-4.55,0) -- (4.78,0) node[right] {$x$};
      \draw[axis line] (0,-3.38) -- (0,4.27) node[left] {$y$};
      \foreach \x in {-2,2}
        \node[fig tick,below=3pt,fill=white] at (\x,0) {$\x$};
      \foreach \y in {-3,3}
        \node[fig tick,below left=1pt] at (0,\y) {$\y$};

      \foreach \x in {-4,0,4} \node[fig point] at (\x,0) {};
      \foreach \x in {-2,2} \node[shortest] at (\x,0) {};
      \ifnum\shear=1\relax
        \def\rowpoints{-3,-1,1,3}
        \node[circle,draw=figblueline,line width=.8pt,minimum size=8.5pt,
          inner sep=0pt] at (1,3) {};
        \draw[figblueline,line width=.55pt] (1.24,3.24) -- (1.88,3.88)
          node[right] {$(1,3)$};
      \else
        \def\rowpoints{-4,-2,0,2,4}
        \draw[figorangeline,line width=1.2pt]
          (.82,2.82) -- (1.18,3.18) (.82,3.18) -- (1.18,2.82);
        \draw[figorangeline,line width=.55pt] (1.24,3.24) -- (1.88,3.88)
          node[right,text=figorangetext] {$(1,3)$};
      \fi
      \foreach \x in \rowpoints
        \foreach \y in {-3,3} \node[fig point] at (\x,\y) {};
      \node[below] at (0,-3.87) {$\name=\Z(2,0)+\Z(\shear,3)$};
    \end{scope}
  }
\end{tikzpicture}

%% file: angular-level.tex
\begin{tikzpicture}[diagram]
  \begin{scope}[x={(1.9cm,0cm)},y={(.56cm,1.52cm)},z={(0cm,1.26cm)}]
    \coordinate (center) at (0,0,0);
    \coordinate (zero) at (0,0,{-1/sqrt(2)});
    \coordinate (z) at (0,0,{1/sqrt(2)});
    \coordinate (x) at ({1/sqrt(2)},1,0);
    \coordinate (y) at ({-1/sqrt(2)},1,0);
    \coordinate (otherX) at ({1/sqrt(2)},-1,0);
    \coordinate (otherY) at ({-1/sqrt(2)},-1,0);
    \path[fig plane] (-.93,-1.15,0) -- (.93,-1.15,0) --
      (.93,1.15,0) -- (-.93,1.15,0) node[left,text=figblueline] {$H$} -- cycle;
  \end{scope}
  \draw[figaxis,densely dashed,line width=.55pt] (zero) -- (center);
  \draw[figorangeline,dashed,line width=.85pt] (y) -- (zero) -- (x);
  \draw[figblueline,line width=1pt] (y) -- (center) -- (x) -- cycle;
  \draw[black!65,line width=.6pt] (center) -- (z);
  \foreach \p in {x,y,otherX,otherY} \node[fig point] at (\p) {};
  \node[fig point,fill=black!75] at (z) {};
  \node[fig point,fill=figorangeline] at (zero) {};
  \node[fig point,fill=white,draw=figblueline,line width=.8pt] at (center) {};
  \node[right=2pt] at (z) {$\vect{z}$};
  \node[below=2pt,text=figorangetext] at (zero) {$\vect{0}$};
  \node[right=2pt,yshift=-.7pt,text=figblueline] at (center) {$\vect{o}_F$};
  \node[above=7pt,text=figblueline] at (x) {$\vect{x}$};
  \node[above=7pt,text=figblueline] at (y) {$\vect{y}$};
  \node at (0,-2.27)
    {$\textcolor{figorangetext}{\cos\angle\vect{x}\vect{0}\vect{y}=\tfrac12}
      \qquad\textcolor{figblueline}{\cos\angle\vect{x}\vect{o}_F\vect{y}=\tfrac13}$};

  \begin{scope}[shift={(4.60,0)}]
    \coordinate (start) at (0,-.92);
    \coordinate (top) at (0,1.34);
    \coordinate (end) at (4.15,1.34);
    \coordinate (step) at ($(start)!.25!(end)$);
    \coordinate (base) at (0,-1.55);
    \fill[figblue!10] (start) -- (top) -- (end) -- cycle;
    \draw[axis line] (base) -- (0,2.01) node[right=1pt] {$P=1/s_h(X)$};
    \draw[axis line] (base) -- (4.82,-1.55);
    \draw[figaxis,densely dotted,line width=.6pt] (end) -- (end |- base);
    \draw[figgreenline,dashed,line width=.85pt] (top) -- (4.54,1.34)
      node[pos=.55,above=1pt,font=\footnotesize] {spherical-code bound};
    \draw[figblueline,line width=1pt] (start) -- (end)
      node[pos=.48,sloped,above=1pt] {$P\ge P_0+j$};
    \draw[figaxis,densely dotted,line width=.6pt]
      (start) -- (step |- start) -- (step |- base);
    \draw[-{Latex[length=4pt]},figorangeline,line width=.8pt]
      (step |- start) -- (step) node[midway,right=1pt,text=figorangetext] {$+1$};
    \node[fig point] at (start) {};
    \node[left=3pt] at (start) {$P_0$};
    \node[left=3pt] at (top) {$M_h$};
    \node[below=1pt,fig tick] at (base) {$0$};
    \node[below=1pt,fig tick] at (step |- base) {$1$};
    \node[below=1pt,fig tick] at (end |- base) {$M_h-P_0$};
    \node at (2.07,-2.27) {Exact-level steps $j$ in window $h$};
  \end{scope}
\end{tikzpicture}

%% file: intrinsic-cut.tex
\begin{tikzpicture}[diagram,
  pole/.style={fig point,rectangle,fill=figgreenline,minimum size=5.3pt}]
  \begin{scope}[x={(1.85cm,0cm)},y={(.49cm,.81cm)}]
    \path[fig plane] (-1.24,-1.2) -- (1.24,-1.2) --
      (1.24,1.2) node[above left,text=figblueline] {$E^\perp$} --
      (-1.24,1.2) -- cycle;
    \foreach \i in {0,...,5} \coordinate (root \i) at ({60*\i}:1);
  \end{scope}
  \draw[figaxis,densely dashed,line width=.55pt] (0,-1.85) -- (0,0);
  \draw[figaxis,line width=.55pt] (0,0) -- (0,1.85);
  \draw[figblueline,line width=1pt] (root 0) -- (root 1) -- (root 2)
    -- (root 3) -- (root 4) -- (root 5) -- cycle;
  \foreach \i in {0,...,5} \node[fig point] at (root \i) {};
  \node[fig point,fill=white,draw=black!70,line width=.65pt] at (0,0) {};
  \node[right=3pt] at (0,0) {$\vect{0}$};

  \draw[mapflow] (3.15,0) -- (4.72,0) node[midway,above] {$\pi_E$};
  \draw[figaxis,line width=.55pt] (5.46,-1.85) -- (5.46,1.85);
  \foreach \h/\v in {1.67/\vect{e},-1.67/-\vect{e}}{
    \node[pole] at (0,\h) {};
    \node[right=3pt,text=figgreenline] at (0,\h) {$\v$};
    \node[pole] at (5.46,\h) {};
    \node[right=5pt,text=figgreenline] at (5.46,\h) {$|F_{\v}|=1$};
  }
  \node[fig point] at (5.46,0) {};
  \node[right=5pt,text=figblueline] at (5.46,0) {$|F_{\vect{0}}|=6$};
\end{tikzpicture}